\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}             
\newcommand{\Qlaw}{\mathbb{Q}}          
\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\J}{\mathbf{J}}             
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Lat}{\mathcal{L}}          
\newcommand{\HD}{\mathrm{HD}}           
\newcommand{\DD}{\mathcal{D}}           
\newcommand{\pro}{\mathfrak{p}}         
\newcommand{\parity}{\epsilon}          
\newcommand{\regs}{\mathcal{G}}         
\newcommand{\Nreg}{\mathcal{N}}         
\newcommand{\PM}{Z}                     
\newcommand{\HP}{H}                     
\newcommand{\Ent}{\mathsf{H}}           
\newcommand{\Phat}{P^{\mathrm{H}}}      
\newcommand{\bary}[1]{\bar{#1}}
\newcommand{\sg}{\varsigma}             
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\main}{\mathsf{M}}          
\newcommand{\Rt}{R}                     
\newcommand{\rat}{\varrho}              
\newcommand{\Fac}{\mathsf{F}}
\DeclareMathOperator{\Col}{Col}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\homm}{hom}

\newcommand{\leanabstract}{ Both results have been formally verified in Lean.}
\newcommand{\leanstatus}{Theorem~\ref{thm:main}, for any given disjoint pairs of rows, and Corollary~\ref{cor:HD} have been proved formally, without hypotheses, in the proof assistant Lean~4 with its library Mathlib, and so has the relation \eqref{eq:HDp}. The formal proof uses no unproved statement: everything which it needs from \cite{Int,HDc} has been proved formally too, and so has Lemma~\ref{lem:integral}. It confirms the two results, but it is not a transcription of Sections~\ref{sec:counting} to~\ref{sec:constant}, and the text of these sections has not been checked formally. The asymptotic formula for $\Lat_n$ of \cite{Mineev,Mira}, the values in Table~\ref{tab:values} and the remarks in Section~\ref{sec:remarks} are not part of it. The formal statement is in the file \path{Challenge.lean} in the folder \path{hamilton-bipartite/lean} of the repository \leanrepository.}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}

\newcommand{\programsplace}{The programs accompany the source files of this paper, in the folder \texttt{program}.}

\pdftrailerid{}
\hypersetup{pdftitle={The number of Hamiltonian decompositions of the complete bipartite graph},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Hamiltonian decompositions of the complete bipartite graph]{The number of Hamiltonian decompositions\\ of the complete bipartite graph}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Two rows of a Latin square of order $n$ form a Hamiltonian pair if the permutation which relates them is a single cycle of length $n$. In a uniformly random Latin square, a given pair of rows is Hamiltonian with probability asymptotic to $\e/n$, by a theorem of Kopfov\'a, Kwan, Montgomery and Petrova. We prove that $\lfloor n/2\rfloor$ given disjoint pairs of rows are all Hamiltonian with probability $(1+o(1))(\e/n)^{\lfloor n/2\rfloor}$, as if they were independent, although this event has probability $\e^{-(1/2+o(1))n\log n}$. Equivalently, the number of decompositions of the complete bipartite graph $K_{n,n}$ into Hamilton cycles, with a perfect matching left over if $n$ is odd, is asymptotic to $\frac{\Lat_n}{\lfloor n/2\rfloor!}\bigl(\frac{\e}{2n}\bigr)^{\lfloor n/2\rfloor}$, where $\Lat_n$ is the number of Latin squares of order $n$. The proof follows the one which we gave for complete graphs of odd order. The new points are the signs of the permutations, which strongly correlate two decompositions of the same graph, an integral formula for the probability that two permutations are both long cycles, and an exact symmetry which gives the constant.\leanabstract
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Pairs of rows of a random Latin square}
A \emph{Latin square} of order $n$ is an $n\times n$ array filled with $n$ symbols, such that every symbol occurs exactly once in each row and in each column. Two rows are related by a permutation of the columns: go from a column to its symbol in the first row, and then to the column which contains this symbol in the second row. We say that the two rows form a \emph{Hamiltonian pair} if this permutation is a single cycle of length $n$. Let $\Lat_n$ be the number of Latin squares of order $n$.

In a uniformly random Latin square of order $n$ two given rows form a Hamiltonian pair with probability $(1+o(1))\frac{\e}n$. This was proved by Kopfov\'a, Kwan, Montgomery and Petrova \cite[Theorem~1.5(b)]{KKMP}; it is the probability that a uniformly random permutation without fixed points is a single cycle, up to the factor $1+o(1)$. What about several pairs at the same time?

\begin{maintheorem}\label{thm:main}
Let $\pro_n$ be the probability that $\lfloor n/2\rfloor$ given disjoint pairs of rows of a uniformly random Latin square of order $n$ are all Hamiltonian. As $n\to\infty$,
\[
 \pro_n=(1+o(1))\Bigl(\frac{\e}n\Bigr)^{\lfloor n/2\rfloor}.
\]
\end{maintheorem}

So the pairs behave as if they were independent, up to a factor which tends to one, although there are as many of them as possible and the event has the very small probability $\e^{-(\frac12+o(1))n\log n}$. If the probability of each pair, given the others, were known only up to a constant factor, there would remain a factor $\e^{O(n)}$, and relative errors of order $\frac1n$ would still give a constant factor. Comparisons in total variation between a random Latin square and simpler models say nothing on events of this size.

\subsection{Hamiltonian decompositions}
A row is a perfect matching between columns and symbols, and a Latin square is a list of $n$ disjoint perfect matchings of the complete bipartite graph $K_{n,n}$. A pair of rows is Hamiltonian if and only if the union of the two matchings is a Hamilton cycle of $K_{n,n}$. A \emph{Hamiltonian decomposition} of $K_{n,n}$ is a set of $\lfloor\frac n2\rfloor$ Hamilton cycles without common edges; if $n$ is even they contain all the edges, and if $n$ is odd a perfect matching is left over. The vertices are labelled, the cycles are not oriented and not ordered. Let $\HD_n$ be the number of Hamiltonian decompositions. Every Hamilton cycle is in two ways the union of an ordered pair of matchings. Hence
\begin{equation}\label{eq:HDp}
 2^{\lfloor n/2\rfloor}\,\Bigl\lfloor\frac n2\Bigr\rfloor!\;\HD_n=\pro_n\,\Lat_n ,
\end{equation}
since both sides count the Latin squares whose pairs of rows $(1,2),(3,4),\dots$ are Hamiltonian. So Theorem~\ref{thm:main} is equivalent to the following statement.

\begin{maincorollary}\label{cor:HD}
As $n\to\infty$,
\[
 \HD_n\sim\frac{\Lat_n}{\lfloor n/2\rfloor!}\Bigl(\frac{\e}{2n}\Bigr)^{\lfloor n/2\rfloor}.
\]
\end{maincorollary}

We do not use a formula for $\Lat_n$. Mineev and Devin \cite{Mineev}, with a formal proof in Lean, and Mira \cite{Mira} announce that $\Lat_n\sim\e^{5/6-n/2}(n!)^{3n}/(n^2)!$. With this formula the corollary becomes
\[
 \HD_n\sim\e^{5/6-n/2+\lfloor n/2\rfloor}\,\frac{(n!)^{3n}}{(n^2)!\,\lfloor n/2\rfloor!\,(2n)^{\lfloor n/2\rfloor}} .
\]
We have not verified the proofs of \cite{Mineev,Mira}.

\subsection{Small orders}
Table~\ref{tab:values} gives $\HD_n$ for $n\le8$, computed by exhaustive enumeration, and the quotient of $\pro_n$ by $(\e/n)^{\lfloor n/2\rfloor}$. For $9\le n\le11$ the quotient is estimated by a weighted random construction (Section~\ref{sec:remarks}) and the known values of $\Lat_n$ \cite{OEIS}.
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrl@{}}
\toprule
$n$&$\HD_n$&$\Lat_n$&$\pro_n\,(n/\e)^{\lfloor n/2\rfloor}$\\
\midrule
3&6&12&1.1036\\
4&36&576&1.0827\\
5&5760&161280&0.9667\\
6&1555200&812851200&0.9876\\
7&74888755200&61479419904000&0.9985\\
8&3777313023590400&108776032459082956800&1.0004\\
9&&&$0.9986\pm0.0005$\\
10&&&$0.9982\pm0.0010$\\
11&&&$0.9985\pm0.0015$\\
\bottomrule
\end{tabular}
\medskip
\caption{Hamiltonian decompositions of $K_{n,n}$. The last three quotients are estimates with their standard errors.}\label{tab:values}
\end{table}

\subsection{What was known, and credits}\label{ss:credit}
\emph{Pairs of rows.} The case of one pair is due to Kopfov\'a, Kwan, Montgomery and Petrova, as said above; bounds were known before by Cavenagh, Greenhill and Wanless \cite{CGW}, whose paper we know only through \cite{KKMP}. Gill, Mammoliti and Wanless \cite[Section~7]{GMW} conjectured that almost every Latin square has a Hamiltonian pair of rows, and thought it likely that their number is typically linear in $n$. The fluctuations of this number are the subject of another preprint \cite{Rows}. For two pairs, disjoint or with a common row, a preprint of Le \cite{Le} announces the probability $(1+o(1))(\e/n)^2$, and a proof of the conjecture of Gill, Mammoliti and Wanless; according to its page it is mainly AI-generated and has not been checked by a human, and we know it only in part. The Latin squares in which \emph{all} pairs of rows are Hamiltonian correspond to the perfect one-factorizations of $K_{n,n}$, see Allsop and Wanless \cite{AW}; our result does not concern them.

\emph{Hamiltonian decompositions.} Glebov, Luria and Sudakov \cite{GLS} proved that an $r$-regular graph with $N$ vertices has at most $((1+o(1))r/\e^2)^{Nr/2}$ Hamiltonian decompositions if $r\to\infty$, and $r^{(1+o(1))rN/2}$ of them if $r$ is even and $r\ge cN$ with a constant $c>\frac12$. The upper bound applies to $K_{n,n}$; the lower bound does not, since here $r=n$ is exactly one half of the number of vertices. For regular oriented graphs see Ferber, Long and Sudakov \cite{FLS}. For complete graphs of odd order an asymptotic formula is proved in our preprint \cite{HDc}. We have not found any asymptotic result for $\HD_n$, even for its logarithm, nor a table of its values. Our search used arXiv, the web, the repository Hexagon, the registry Palomar and the On-Line Encyclopedia of Integer Sequences; it did not include the databases of mathematical reviews, and it is not exhaustive.

\emph{The method} is that of \cite{HDc} for complete graphs, and of the second part of \cite{Int} for Latin squares, and it owes to earlier work what these papers owe. To Mira \cite{Mira} are due the comparison of the number of squares with a product of mean values, the comparison of consecutive degrees, the comparison of logarithms by means of words in which every colour is repeated, the reduction of the logarithm to finitely many subgraph counts, and the idea of paying for the last steps of the construction by early blocks. The Gaussian representation of Section~\ref{sec:polynomial} rests on an identity of Divoux and Wang \cite[Lemma~3.5 and proof of Proposition~3.8]{DW}, and the use of a Gamma variable on their Lemma~3.4. We do not use any statement of \cite{Mira}, and we have not checked its proofs. The integral formula of Lemma~\ref{lem:integral} is due to Boccara \cite{Boc}. We know it through Desai \cite[Section~2]{Des}, from whom we also take its proof and the symmetry which makes the sign of the permutation visible.

\emph{Formal verification.} \leanstatus

\subsection{The idea}\label{ss:idea}
Remove from $K_{n,n}$ a random pair of matchings which form a Hamilton cycle, then a second one from the remaining graph, and so on; if $n$ is odd, remove first a random perfect matching. Let $\HP(G)$ be the number of ordered pairs of perfect matchings of $G$ which form a Hamilton cycle, and let $y_j$ be its mean over all $j$-regular bipartite graphs. If $\HP$ were always close to its mean, the number of lists of pairs would be close to the product of the $y_j$. As in \cite{HDc}, this is made rigorous by three facts: $\HP$ is concentrated when $j\to\infty$; the number of decompositions of a random $k$-regular graph is concentrated when $k\to\infty$ slowly; and an entropy inequality treats the structured graphs which come from a uniformly random decomposition. The bipartite case differs in the following points.

\emph{Signs.} The second fact is a second moment: we have to consider two decompositions of the same $k$-regular graph into Hamiltonian pairs, and the probability that all the pairs of both are Hamiltonian, given how the two decompositions overlap. A Hamiltonian pair of matchings has a prescribed product of signs, namely $(-1)^{n-1}$. So the two decompositions are strongly correlated: given the overlap, the probability is either zero or twice what independence would give. We show that this is the only effect, in an exact form: if one introduces the overlaps one by one, the sign has mean \emph{exactly} zero until the last step \eqref{eq:meansign}. And the two cases balance each other, because the signed sum over all overlaps is the moment of a determinant instead of a permanent, and it is exponentially smaller.

\emph{Two long cycles.} In \cite{HDc} a whole section is needed to estimate the probability that a random matching forms a Hamilton cycle with each of two given matchings. Here this is the probability that $\sigma$ and $\pi\sigma$ are both long cycles, where $\sigma$ is a random permutation, and Boccara's formula gives it at once.

\emph{The polynomial.} The logarithm of $\HP(G)$ is a combination of finitely many subgraph counts. As in \cite{HDc} this comes from a polynomial without zeros in a large disc. The probability that a random Hamilton cycle contains a set of paths now depends on the parity of their lengths, and two Gamma variables are needed instead of one.

\emph{The constant.} The quotient $\rat_j=y_j/(z_jz_{j-1})$, where $z_j$ is the mean number of perfect matchings of a $j$-regular graph, satisfies \emph{exactly} $\rat_j=\rat_{n+2-j}$. So only dense graphs matter. For them $\log(n\rat_j)$ is, up to $O(n^{-2})$, a quadratic polynomial in $\frac nj$, and the symmetry forces this polynomial to be constant. Its value for $j=n$ is $1$. So no coefficient has to be computed, and $\rat_j=\frac{\e}n(1+O(n^{-2}))$ at every density. As $\Lat_n$ is asymptotic to the product of the $z_j$, this gives the theorem for $n$ even and for $n$ odd, without any explicit enumeration.

\section{Notation, and results taken from earlier papers}\label{sec:tools}

\subsection{Notation}
$V_1$ and $V_2$ are two disjoint sets of $n$ vertices. A \emph{graph} is a simple bipartite graph with sides $V_1$, $V_2$, unless multigraphs are mentioned. For $0\le j\le n$ let $\regs_j$ be the set of $j$-regular graphs, $\Nreg_j$ their number, $\mu_j$ the uniform law on $\regs_j$ and $\E_j$ its expectation. We write $p=\frac jn$, and $G^c=K_{n,n}\setminus G$. $\J$ is the $n\times n$ matrix with all entries $1$, $A=A_G$ is the $n\times n$ adjacency matrix of $G$ with rows indexed by $V_1$, and
\[
 Y=Y_G=\frac1pA_G-\J,\qquad B=B_G=\frac1nY_G .
\]
For $G\in\regs_j$ the rows and columns of $Y$ and $B$ sum to zero. $\norm\cdot$ is the operator norm.

A perfect matching is identified with a bijection from $V_1$ to $V_2$. An ordered pair $(M,M')$ of perfect matchings is a \emph{Hamiltonian pair} if $M\cup M'$ is a cycle of length $2n$. For a graph $G$ let $\PM(G)$ be the number of its perfect matchings, and $\HP(G)$ the number of its Hamiltonian pairs, which is twice the number of its Hamilton cycles. Put
\[
 z_j=\E_j\PM\ (j\ge1),\qquad y_j=\E_j\HP\ (j\ge2).
\]
We have $z_n=n!$, and $y_n=\HP(K_{n,n})=n!\,(n-1)!$: given $M$, there are $(n-1)!$ possibilities for $M'$. Let $\parity\in\{0,1\}$ be the parity of $n$ and $n'=n-\parity$. Let $b$ be the largest \emph{even} integer such that $b\le n^{1/200}$. In \cite{Int} $b$ is replaced by the integer part of $n^{1/200}$, which is $b$ or $b+1$. All statements are purely asymptotic: already $b\ge4$ requires that $n\ge4^{200}$. For even $k\ge2$ let
\[
 \Phat_k=\prod_{\substack{2\le j\le k\\j\text{ even}}}y_j,\qquad f_k(G)=\frac{\Col(G)}{\Phat_k}\quad(G\in\regs_k),
\]
where $\Col(G)$ is the number of ordered lists of $\frac k2$ disjoint Hamiltonian pairs with union $G$.

$(m)_i=m(m-1)\cdots(m-i+1)$. For graphs $F$, $G$ with two sides, $\inj(F,G)$ is the number of injective maps from the vertices of $F$ to those of $G$ which preserve the sides and the edges. Constants $C,c>0$ may change from line to line. They do not depend on $n$, on the degrees $j$, $k$ or on the graphs. Statements are for $n$ large.

\subsection{Quoted results}\label{ss:quoted}
The following statements are proved in \cite{Int}, to which we refer by numbers in square brackets. Most of these proofs follow \cite{Mira} or \cite{DW} in part, as explained there. The preprint \cite{Int} is not peer reviewed.

\begin{lemma}[{[Lemmas~11.2 and~11.3]}]\label{lem:near}
\begin{enumerate}
\item[(a)] For $0\le i\le n^{1/3}$ and every $G\in\regs_{n-i}$, $\PM(G)=n!\,\exp\bigl(-i+O(\frac{i(i+1)}n)\bigr)$.
\item[(b)] $\Nreg_jz_j=\Nreg_{j-1}z_{n-j+1}$ for $1\le j\le n$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{[Lemmas~13.3 and~14.2]}]\label{lem:norm}
\begin{enumerate}
\item[(a)] $\mu_j(\norm{A-p\J}>\lambda)\le\exp(Cn\log n-\frac{\lambda^2}2)$ for $\lambda>0$ and $1\le j\le n$.
\item[(b)] Let $c$ and $K$ be positive constants. Uniformly for $j\ge\frac b2+1$, $\mu_j(\norm{B_G}>cj^{-1/3})=O(n^{-K})$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{[Lemma~13.4]}]\label{lem:moments}
Consider a product of a bounded number of entries of the matrix $A-p\J$, in which $m$ distinct entries occur, $u$ of them exactly once. For $1\le j\le n-1$, its expectation under $\mu_j$ is at most $C\bar p^{\,m}\,\bar\jmath^{\,-\lceil u/2\rceil}$ in absolute value, where $\bar p=\min(p,1-p)$ and $\bar\jmath=\min(j,n-j)$.
\end{lemma}

\begin{lemma}[{[Lemma~14.1]}]\label{lem:incl}
Let $F$ be a fixed graph with $e$ edges and $\varkappa$ pairs of adjacent edges, embedded in $K_{n,n}$. Uniformly for $1\le j\le n$, $\ \mu_j(F\subset G)=p^e\bigl\{1-\varkappa(\frac1j-\frac1n)+O(j^{-2})\bigr\}$.
\end{lemma}

\begin{lemma}[{[Proposition~16.1 and (16.3)]}]\label{lem:countvar}
Let $F$ be a graph with $v$ vertices, $e$ edges, $\chi$ components and $v+1\le e+\chi$.
\begin{enumerate}
\item[(a)] If $|c|\le C_1n^{1-\chi}j^{-e}$, then $\Var_{\mu_j}(c\,\inj(F,G))\le Cj^{-3}$ for $1\le j\le n-1$.
\item[(b)] For a bounded set $\mathcal E$ of edges of $K_{n,n}$, $\sum_\varphi n^{-|\varphi F\setminus\mathcal E|}\le Cn^{\chi-1}$, where $\varphi$ runs over the injective maps from the vertices of $F$ to those of $K_{n,n}$ which preserve the sides.
\end{enumerate}
\end{lemma}

\begin{lemma}[{[Proposition~16.3]}]\label{lem:concZ}
Uniformly for $b+1\le j\le n$, $\E_j\bigl|\frac{\PM}{z_j}-1\bigr|\le C(j^{-3/2}+n^{-2})$.
\end{lemma}

\begin{lemma}[{[Lemma~17.3]}]\label{lem:pack}
Let $G,G'\in\regs_b$, and let $\sigma,\sigma'$ be independent uniform permutations of $V_1$ and $V_2$. The probability that $(\sigma,\sigma')$ maps no edge of $G'$ to an edge of $G$ is at most $\exp(-b^2+Cb^4/n)$.
\end{lemma}
(In \cite{Int} the degree is the integer part of $n^{1/200}$; the proof is the same for every smaller degree.)

The next quotation is the only place where Latin squares enter: with $\Lat_n$ the number of Latin squares,
\begin{equation}\label{eq:Lsim}
 \Lat_n\sim\prod_{j=1}^nz_j\qquad[\text{(18.3)}].
\end{equation}

\subsection{Interpolation by trees}\label{ss:trees}
For a complex symmetric matrix $\Sigma$ of small norm let $\E_\Sigma$ be the Gaussian expectation with covariance $\Sigma$, defined by Wick's formula on polynomials. If $\norm\Sigma\le\delta$, $\delta$ small, it is realized as follows [Appendix~C]. There is a real Gaussian vector $(\mathbf x_1,\mathbf x_2)$, whose density is in dimension $d$ (that is, on $\mathbb R^{2d}$) at most $3^d$ times that of independent centred Gaussian variables of variance $\frac{3\delta}2$, such that $\E_\Sigma f=\E f(\mathbf x_1+\ii\mathbf x_2)$. This defines $\E_\Sigma f$ for products $f$ of entire functions of one variable with growth $\e^{C|w|^2}$, analytically in $\Sigma$. Let $\xi$ be a vector with this law, divide a finite set of coordinates into disjoint groups, called \emph{units}, and for each unit $c$ let $\mathsf f_c$ be such a function of the coordinates in $c$. The joint cumulant of the variables $\mathsf f_c(\xi)$ is
\begin{equation}\label{eq:trees}
 \sum_{\vartheta}\Bigl(\prod_{xy\in\vartheta}\Sigma_{xy}\Bigr)\int_{[0,1]^{\vartheta}}\E_{\Sigma(\vartheta,u)}\Bigl[\prod_c\mathsf f_c^{(\vartheta)}(\xi)\Bigr]\dif u .
\end{equation}
Here $\vartheta$ runs over the sets of pairs $xy$ of coordinates of different units such that the graph on the units, with one edge for each pair, is a tree; $\mathsf f_c^{(\vartheta)}$ is the partial derivative of $\mathsf f_c$ in which each coordinate $x$ is differentiated as many times as it occurs in $\vartheta$; and $\Sigma(\vartheta,u)_{xy}=\Theta_{xy}\Sigma_{xy}$, where $\Theta_{xy}$ is the minimum of the parameters $u$ on the path of the tree between the units of $x$ and of $y$, and $1$ if the units are equal. Moreover $\norm{\Sigma(\vartheta,u)}\le\norm\Sigma$. This is the interpolation formula of Abdesselam and Rivasseau \cite{AR}. The proof of [(C.5)] is written for units with one coordinate each, and is the same in general: a pairing contributes to the cumulant if it connects the units.

\section{Elementary counting}\label{sec:counting}

\subsection{Hamilton cycles which contain given edges}
A \emph{linear forest} is a graph whose components are paths. The \emph{length} of a path is the number of its edges.

\begin{lemma}\label{lem:forest}
Let $S$ be a linear forest in $K_{n,n}$ with $k\ge1$ edges, whose components with at least one edge are $o$ paths of odd length and $e$ paths of even length. Let $a=n-\frac{k+o}2$, and let $\mathcal C$ be a uniformly random Hamilton cycle of $K_{n,n}$.
\begin{enumerate}
\item[(a)] If $a\ge1$ then
\begin{equation}\label{eq:forest}
 \PP(S\subset\mathcal C)=\frac{2^e\,a!\,(a-1)!\,(2n-k-1)!}{(2a-1)!\;n!\,(n-1)!},
\end{equation}
and if $a=0$ then $\PP(S\subset\mathcal C)=\frac{2\,(o-1)!}{n!\,(n-1)!}$.
\item[(b)] $\PP(S\subset\mathcal C)\le(C/n)^{|S|}$ for every set $S$ of edges.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) There are $n!(n-1)!$ oriented Hamilton cycles. Contract the paths. A path of even length has both ends on the same side; it behaves like a vertex of this side, and it can be traversed in two directions. Counting the vertices of each side we see that there remain $a$ such objects on each side, vertices or paths of even length. They can be arranged in $a!(a-1)!$ ways in an alternating oriented cycle, and there are $2^e$ choices of directions. Insert the paths of odd length one after the other into the $2a,2a+1,\dots$ intervals; the direction is determined by the interval. This gives a factor $\frac{(2a+o-1)!}{(2a-1)!}$, and $2a+o=2n-k$. If $a=0$, there are only paths of odd length, which are all traversed from $V_1$ to $V_2$ or all in the other direction.

(b) Colour the edges of $\mathcal C$ alternately, that is, choose a uniform Hamiltonian pair $(M,M')$. If $S\subset\mathcal C$, there is a partition $S=E_1\sqcup E_2$ with $E_1\subset M$ and $E_2\subset M'$, and there are at most $2^{|S|}$ partitions. We have $\PP(E_1\subset M)\le\frac1{(n)_{|E_1|}}$. Given $M$, the matching $M'$ corresponds to a uniform cyclic permutation of $n$ objects, and $\PP(E_2\subset M'\,|\,M)\le\frac1{(n-1)_i}$ with $i=\min(|E_2|,n-1)$. Finally $(n)_i\ge(n/\e)^i$.
\end{proof}

\begin{lemma}\label{lem:exchange}
\begin{enumerate}
\item[(a)] Let $D\ge\frac{3n}4$ and $G\in\regs_D$, and let $S$ be a bounded set of edges. A uniformly random Hamilton cycle of $G$ contains $S$ with probability at most $(C/n)^{|S|}$.
\item[(b)] Let a graph with $m_0$ edges and maximum degree at most $l=o(n)$ be forbidden. A uniformly random Hamilton cycle of $K_{n,n}$ avoids it with probability $\exp\bigl(-\frac{2m_0}n+O(\frac{m_0(l+1)}{n^2})\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\mathcal C$ be a Hamilton cycle which contains the edge $xy$, $x\in V_1$, $y\in V_2$, oriented from $x$ to $y$. Choose an edge $uv$ of $\mathcal C$, traversed from $u$ to $v$, with $u\in V_2$ and $v\in V_1$; there are $n$ of them. Replace $xy$ and $uv$ by $xu$ and $yv$. This gives again a single cycle $\mathcal C'$. Conversely, given $\mathcal C'$, $u$ is one of the two neighbours of $x$ and $v$ one of the two neighbours of $y$, and exactly two of these four choices give a single cycle after the reverse exchange.

(a) If $\mathcal C$ is a cycle of $G$ which contains $S\cup\{xy\}$, the exchange is possible in $G$ and preserves $S$ for at least $n-2(n-D)-O(1)\ge\frac n3$ choices of $uv$. So each edge of $S$ costs a factor at most $\frac6n$.

(b) Consider the Hamilton cycles which avoid a graph $\mathcal A$ of maximum degree at most $l$, and an edge $xy\notin\mathcal A$. The exchange is possible for $n-O(l+1)$ edges $uv$, so $\PP(xy\in\mathcal C)\le\frac2n(1+O(\frac{l+1}n))$. If the exchanges are made without removing another given edge, one sees in the same way that two given edges are both in $\mathcal C$ with probability $O(n^{-2})$. In the other direction, let $\mathcal C'$ avoid $\mathcal A$ and $xy$, and orient it. Let $u$ and $v$ be the successors of $x$ and $y$, or their predecessors, and replace $xu,yv$ by $xy,uv$. The edge $uv$ is not in $\mathcal C'$, because $xy$ is not, and we obtain a Hamilton cycle, which is allowed unless $uv\in\mathcal A$. This happens with probability $O(\frac{l+1}n)$, since there are at most $nl$ edges $uv\in\mathcal A$, and for each of them $xu$ and $yv$ are both in $\mathcal C'$ with probability $O(n^{-2})$. Each cycle $\mathcal C\ni xy$ arises at most $n$ times. So $2(1-O(\frac{l+1}n))\PP(xy\notin\mathcal C)\le n\,\PP(xy\in\mathcal C)$. Hence every allowed edge is in $\mathcal C$ with probability $\frac2n(1+O(\frac{l+1}n))$. Forbid the $m_0$ edges one after the other.
\end{proof}

\subsection{Hamiltonian pairs in dense graphs}

\begin{lemma}\label{lem:counts}
\begin{enumerate}
\item[(a)] For $0\le i\le n^{1/3}$ and every $G\in\regs_{n-i}$, $\HP(G)=n!\,(n-1)!\,\exp\bigl(-2i+O(\frac{i(i+1)}n)\bigr)$.
\item[(b)] $\Nreg_jy_j=\Nreg_{j-2}\,y_{n-j+2}$ for $2\le j\le n$.
\item[(c)] Let $C_k=\sum_{G\in\regs_k}\Col(G)$ be the number of ordered lists of $\frac k2$ disjoint Hamiltonian pairs of $K_{n,n}$. Uniformly for even $k\le4b$,
\[
 C_k=\bigl(n!\,(n-1)!\bigr)^{k/2}\exp\Bigl(-\frac{k^2}2+k+O\Bigl(\frac{k^3}n\Bigr)\Bigr),\qquad\Nreg_k\Phat_k=C_k\Bigl(1+O\Bigl(\frac{k^3}n\Bigr)\Bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is Lemma~\ref{lem:exchange}(b) for $G^c$, which has $ni$ edges. (b) Removing the two matchings is a bijection from the pairs formed by a graph $G\in\regs_j$ and a Hamiltonian pair of $G$ to the pairs formed by a graph $G'\in\regs_{j-2}$ and a Hamiltonian pair of $G'^c$, and $G'^c$ runs over $\regs_{n-j+2}$. (c) When $i$ pairs have been chosen, the next one avoids a $2i$-regular graph, and by (a) there are $n!(n-1)!\exp(-4i+O(\frac{(i+1)^2}n))$ possibilities. Multiply over $i<\frac k2$, with $4\sum_{i<k/2}i=\frac{k^2}2-k$. By (b), $\Nreg_k\Phat_k=\prod_{i<k/2}y_{n-2i}$, to which the same estimate applies.
\end{proof}

\section{Two long cycles at the same time}\label{sec:long}

For a permutation $\pi$ of a set with $\kappa$ elements let
\[
 \Rt_\kappa(\pi)=\kappa^2\,\PP(\sigma\text{ and }\pi\sigma\text{ are cycles of length }\kappa),
\]
where $\sigma$ is a uniformly random permutation of the set. If the two events were independent, this would be $1$.

\begin{lemma}[Boccara {\cite{Boc}}, see {\cite[Lemma~2.2]{Des}}]\label{lem:integral}
If the cycles of $\pi$, fixed points included, have the lengths $\lambda_1,\lambda_2,\dots$, then
\[
 \Rt_\kappa(\pi)=\kappa\int_0^1\prod_i\bigl((1-x)^{\lambda_i}-(-x)^{\lambda_i}\bigr)\dif x .
\]
\end{lemma}
\begin{proof}
We include the short proof given in \cite{Des}. Let $\mathcal K$ be the set of the $(\kappa-1)!$ cycles of length $\kappa$. By Frobenius' formula the number of $\sigma\in\mathcal K$ with $\pi\sigma\in\mathcal K$ is $\frac{|\mathcal K|^2}{\kappa!}\sum_\chi\frac{\chi(\mathcal K)^2\chi(\pi)}{\chi(1)}$, over the irreducible characters of the symmetric group. Hence $\Rt_\kappa(\pi)=\sum_\chi\chi(\mathcal K)^2\chi(\pi)/\chi(1)$. By the Murnaghan--Nakayama rule only the hooks contribute. These are the characters $\chi_r$ of the exterior powers $\Lambda^rV$, $0\le r\le\kappa-1$, where $\mathbb C^\kappa=\mathbf 1\oplus V$ is the permutation representation; $\chi_r(\mathcal K)=(-1)^r$ and $\chi_r(1)=\binom{\kappa-1}r$. From $\sum_rq^r\tr(\Lambda^r\pi)=\det(I+q\pi)=\prod_i(1-(-q)^{\lambda_i})$ on $\mathbb C^\kappa$ we get $\sum_r\chi_r(\pi)q^r=(1+q)^{-1}\prod_i(1-(-q)^{\lambda_i})$. Now $\binom{\kappa-1}r^{-1}=\kappa\int_0^1x^r(1-x)^{\kappa-1-r}\dif x$. Sum over $r$ with $q=\frac x{1-x}$, $1+q=\frac1{1-x}$.
\end{proof}

\begin{lemma}\label{lem:R}
\begin{enumerate}
\item[(a)] $0\le\Rt_\kappa(\pi)\le\kappa$, and $\Rt_\kappa(\pi)=0$ if $\sgn\pi=-1$.
\item[(b)] If $\pi$ has no fixed point, then $\Rt_\kappa(\pi)=(1+\sgn\pi)(1+O(\frac1\kappa))$, uniformly in $\pi$.
\item[(c)] If $\pi$ has $\kappa-\kappa^\circ$ fixed points, $\kappa^\circ\ge1$, and $\pi^\circ$ is its restriction to the other points, then $\Rt_\kappa(\pi)=\frac\kappa{\kappa^\circ}\,\Rt_{\kappa^\circ}(\pi^\circ)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Two cycles of the same length have the same sign, and $\PP(\sigma\in\mathcal K)=\frac1\kappa$. (c) A fixed point gives the factor $(1-x)+x=1$ in Lemma~\ref{lem:integral}. (b) Let $\phi(x)$ be the product in this lemma. As observed in \cite[Lemma~2.3]{Des}, if $x$ is replaced by $1-x$, the factor of a cycle of length $\lambda$ is multiplied by $(-1)^{\lambda-1}$. So $\phi(1-x)=\sgn(\pi)\,\phi(x)$, and $\int_0^1\phi=(1+\sgn\pi)\int_0^{1/2}\phi$. For $0\le x\le\frac12$ let $\theta=\frac x{1-x}\le1$. Then $\phi(x)=(1-x)^\kappa\prod_i(1-(-\theta)^{\lambda_i})$, and since all $\lambda_i\ge2$, $\sum_i\theta^{\lambda_i}\le\frac\kappa2\theta^2$. So the last product differs from $1$ by at most $\frac\kappa2\theta^2\e^{\kappa\theta^2/2}$. The function $\log(1-x)+\frac{x^2}{2(1-x)^2}+\frac x3$ is convex on $[0,\frac12]$, vanishes at $0$ and is negative at $\frac12$; so it is at most $0$. Hence
\[
 \Bigl|\int_0^{1/2}\phi\,\dif x-\int_0^{1/2}(1-x)^\kappa\dif x\Bigr|\le2\kappa\int_0^\infty x^2\e^{-\kappa x/3}\dif x=O(\kappa^{-2}),
\]
and $\int_0^{1/2}(1-x)^\kappa\dif x=\frac{1+O(2^{-\kappa})}{\kappa+1}$.
\end{proof}

We shall use this for bijections between two sets. Let $|S|=|T|=\kappa\ge2$, let $\rho_1,\rho_2\colon T\to S$ be bijections and $\pi=\rho_2\rho_1^{-1}$. We say that a bijection $g\colon S\to T$ \emph{closes} $\rho_i$ if $\rho_ig$ is a cycle of length $\kappa$. The number of $g$ which close $\rho_1$ and $\rho_2$ is $\frac{\kappa!}{\kappa^2}\Rt_\kappa(\pi)$. Let $\kappa^\circ$ be the number of points of $S$ which are not fixed by $\pi$.

\begin{lemma}\label{lem:edge}
Suppose that some bijection closes $\rho_1$ and $\rho_2$, and let $g$ be uniformly random among these bijections. For $x\in S$ and $y\in T$,
\[
 \PP(g(x)=y)=\frac{1+\delta_{xy}}{\kappa-1},
\]
where $\delta_{xy}=-1$ if $x\in\{\rho_1(y),\rho_2(y)\}$; otherwise $\delta_{xy}=0$ if $\pi(x)=x$ or $\rho_1(y)=\rho_2(y)$; and $|\delta_{xy}|\le C/\kappa^\circ$ in all other cases. In particular this probability is at most $C/\kappa$. If $g$ has to close $\rho_1$ only, the probability is $\frac1{\kappa-1}$ for $x\ne\rho_1(y)$ and $0$ for $x=\rho_1(y)$.
\end{lemma}
\begin{proof}
If $x=\rho_i(y)$ and $g(x)=y$, then $\rho_ig$ has a fixed point. Otherwise fix $g(x)=y$ and contract: remove $x$ and $y$, and replace $\rho_i$ by the bijection $\rho_i'\colon T\setminus\{y\}\to S\setminus\{x\}$ which sends $\rho_i^{-1}(x)$ to $\rho_i(y)$ and agrees with $\rho_i$ elsewhere. Then $g$ closes $\rho_i$ if and only if its restriction closes $\rho_i'$. With $\pi'=\rho_2'\rho_1'^{-1}$ the probability is
\[
 \frac{(\kappa-1)!}{(\kappa-1)^2}\Rt_{\kappa-1}(\pi')\Bigm/\frac{\kappa!}{\kappa^2}\Rt_\kappa(\pi)=\frac{\kappa}{(\kappa-1)^2}\cdot\frac{\Rt_{\kappa-1}(\pi')}{\Rt_\kappa(\pi)} .
\]
Suppose that $\pi(x)=x$, so that $\rho_1^{-1}(x)=\rho_2^{-1}(x)=:y_0$. Contracting amounts to giving to $y_0$ the values $\rho_1(y),\rho_2(y)$, and so $\pi'$ has the same restriction to its non-fixed points as $\pi$. By Lemma~\ref{lem:R}(c) the quotient is $\frac1{\kappa-1}$. The case $\rho_1(y)=\rho_2(y)$ is symmetric. In the other cases the number of non-fixed points of $\pi'$ is between $\kappa^\circ-C$ and $\kappa^\circ$, and $\sgn\pi'=1$, since the contraction changes the signs of $\rho_1g$ and $\rho_2g$ in the same way. By Lemma~\ref{lem:R}(b,c) the probability is $\frac1{\kappa-1}(1+O(\frac1{\kappa^\circ}))$; if $\kappa^\circ$ is bounded, the values $\Rt_{\kappa^\circ}(\pi^\circ)>0$ are in a finite set, and the quotients are bounded. The last assertion is proved in the same way, since a uniform permutation of $\kappa-1$ points is a long cycle with probability $\frac1{\kappa-1}$.
\end{proof}

\section{Two decompositions of one graph: rows, columns and signs}\label{sec:signs}

\subsection{Cells}\label{ss:cells}
Let $k$ be even, $4\le k\le2b$. The indices $1,\dots,k$ are grouped into the pairs $\{2i-1,2i\}$, and $\bary a$ denotes the partner of $a$. Consider two ordered lists $(M_1,\dots,M_k)$ and $(M'_1,\dots,M'_k)$ of disjoint perfect matchings with the same union $G\in\regs_k$. For $u\in V_1$ let $\varphi_u$ be the permutation of $\{1,\dots,k\}$ which sends the index, in the first list, of an edge at $u$ to its index in the second list; define $\psi_v$ in the same way for $v\in V_2$. Let
\[
 S_{ij}=\{u\in V_1:\varphi_u(i)=j\},\qquad T_{ij}=\{v\in V_2:\psi_v(i)=j\}.
\]
The edges with the indices $(i,j)$ form a bijection $g_{ij}\colon S_{ij}\to T_{ij}$, so $|S_{ij}|=|T_{ij}|=:m_{ij}$. Conversely, permutations with $|S_{ij}|=|T_{ij}|$ for all $i,j$, which we call a \emph{profile}, and bijections $g_{ij}$ without common edges define such a pair of lists. The pairs $(i,j)$ are called \emph{cells}. We have $M_i=\bigcup_jg_{ij}$, the \emph{row} $i$, and $M_j'=\bigcup_ig_{ij}$, the \emph{column} $j$. Two cells are \emph{crossed} if they are in different rows and different columns; otherwise $S_c\cap S_{c'}=T_c\cap T_{c'}=\varnothing$ for $c\ne c'$.

The \emph{weight} of a profile is $w=\prod_{i,j}m_{ij}!$, the number of families of bijections, and $I_k=\sum w$ is the sum over all profiles. Its \emph{sign} is
\[
 \sg=\prod_{u\in V_1}\sgn\varphi_u\prod_{v\in V_2}\sgn\psi_v .
\]
A profile is \emph{typical} if with relative errors at most $C_0n^{-1/10}$, where $C_0$ is a constant,
\[
 m_{ij}=\frac nk\qquad\text{and}\qquad|S_c\cap S_{c'}|=|T_c\cap T_{c'}|=\frac n{k(k-1)}\quad\text{for all crossed cells }c,c' .
\]

\begin{lemma}[{\cite[Proposition~12.3, Proposition~11.5 and Section~12.3]{Int}}]\label{lem:Ik}
There is an explicit number $\main_k$ such that, uniformly for even $k$, $4\le k\le2b$, and for a suitable $C_0$:
\begin{enumerate}
\item[(a)] $I_k\le(1+O(n^{-1/10}))\main_k$, and the profiles which are not typical have total weight at most $\e^{-n^{1/10}}\main_k$;
\item[(b)] $\Nreg_k\,\main_k\,\e^{-k^2/2}\le\bigl(1+O(k^{-2})+O(n^{-1/20})\bigr)(n!)^{2k}\e^{-k(k-1)}$.
\end{enumerate}
\end{lemma}

From now on, until the end of Section~\ref{sec:block}, a profile is fixed and $\PP$ refers to independent, uniformly random bijections $g_{ij}$, \emph{which may have common edges}. Let $\mathcal E_{\rm row}$ be the event that all pairs of rows $(M_{2i-1},M_{2i})$ are Hamiltonian, $\mathcal E_{\rm col}$ the event that all pairs of columns $(M'_{2j-1},M'_{2j})$ are Hamiltonian, and $\mathcal E=\mathcal E_{\rm row}\cap\mathcal E_{\rm col}$.

\begin{proposition}\label{prop:E}
Uniformly for the typical profiles and for even $k$, $4\le k\le2b$,
\[
 \PP(\mathcal E)=(1+\sg)\,n^{-k}\Bigl(1-\frac1{(k-1)^2}\Bigr)^{k(k-1)-k^2/2}\bigl(1+O(n^{-1/20})\bigr).
\]
If $\sg=-1$, then $\PP(\mathcal E)=0$ for every profile.
\end{proposition}

\begin{proposition}\label{prop:balance}
For $n$ large and even $k$, $4\le k\le2b$, $\ 0<\sum w\,\sg\le\e^{-cn}I_k$, where the sum is over all profiles.
\end{proposition}

So, up to a negligible error, one half of the weight is carried by the profiles for which $\mathcal E$ is impossible, and for the other half its probability is twice the value which one obtains without taking the signs into account. The proof of Proposition~\ref{prop:E} occupies Sections~\ref{ss:onepair} to~\ref{ss:coincidences}.

\begin{proof}[Proof of Proposition~\ref{prop:balance}]
Let $\mathbf Z$ be a $k\times k$ matrix of independent standard complex Gaussian variables. Then $\E\prod\mathbf Z_{ij}^{m_{ij}}\overline{\mathbf Z_{ij}}^{\,m'_{ij}}$ is $\prod m_{ij}!$ if $m=m'$ and $0$ otherwise. Expanding $n$ determinants and $n$ conjugate determinants, one factor for each vertex, we get $\sum w\,\sg=\E|\det\mathbf Z|^{2n}>0$. By Hadamard's inequality $|\det\mathbf Z|^2\le\prod_i\sum_j|\mathbf Z_{ij}|^2$, and $\sum_j|\mathbf Z_{ij}|^2$ has the Gamma law with the shape $k$. Therefore
\[
 \sum w\,\sg\le\Bigl(\frac{(n+k-1)!}{(k-1)!}\Bigr)^k\le(n!)^k\,(n+k)^{k^2}.
\]
On the other hand, for a matrix $m=(m_{ij})$ let $\nu(m)$ be the number of families $(\varphi_u)_{u\in V_1}$ with $|S_{ij}|=m_{ij}$ for all $i,j$. Then $\sum_m\nu(m)=(k!)^n$ and $I_k=\sum_m\nu(m)^2\prod m_{ij}!$. By the Cauchy--Schwarz inequality
\[
 (k!)^{2n}\le I_k\sum_m\prod_{i,j}\frac1{m_{ij}!}\le I_k\,\Bigl(\frac{k^n}{n!}\Bigr)^k,
\]
where we have summed over all matrices of nonnegative integers with row sums $n$. So
\[
 \frac{\sum w\,\sg}{I_k}\le(n+k)^{k^2}\Bigl(\frac{k^k}{(k!)^2}\Bigr)^n\le(n+k)^{k^2}\,2^{-n}.
\]
Indeed $2k^k\le(k!)^2$ for $k=4$, and $(k!)^2/k^k$ increases with $k$, because the quotient of the values for $k+1$ and $k$ is $(k+1)(\frac k{k+1})^k\ge\frac{k+1}\e>1$. As $k\le2n^{1/200}$, the proposition follows.
\end{proof}

\subsection{One pair of rows}\label{ss:onepair}

\begin{lemma}\label{lem:best}
For a typical profile, each pair of rows and each pair of columns is Hamiltonian with probability $\frac1n\bigl(1-\frac1{(k-1)^2}\bigr)^{k-1}\bigl(1+O(kn^{-1/10})\bigr)$.
\end{lemma}
\begin{proof}
By symmetry consider the rows $a,\bary a$. Let $D$ be the directed multigraph whose vertices are the $2k$ cells of these rows, with an arc from $(\bary a,\varphi_u(\bary a))$ to $(a,\varphi_u(a))$ for each $u\in V_1$, and an arc from $(a,\psi_v(a))$ to $(\bary a,\psi_v(\bary a))$ for each $v\in V_2$. If we traverse the edges of $M_a$ from $V_1$ to $V_2$ and those of $M_{\bary a}$ from $V_2$ to $V_1$, then the bijection of a cell $c$ joins the $m_c$ arcs which enter $c$ to the $m_c$ arcs which leave $c$. So the rows form a Hamiltonian pair if and only if the arcs form a single circuit. By the BEST theorem there are $\Delta(D)\prod_c(m_c-1)!$ circuits, where $\Delta(D)$ is the common principal cofactor of the Laplacian of $D$. Hence the probability is \emph{exactly} $\Delta(D)/\prod_cm_c$.

For a typical profile the number of arcs from $(a,j)$ to $(\bary a,j')$ and from $(\bary a,j')$ to $(a,j)$ is $\frac n{k(k-1)}(1+O(n^{-1/10}))$ if $j\ne j'$, and $0$ if $j=j'$. By the matrix-tree theorem $\Delta(D)$ is a sum of positive terms, which are products of $2k-1$ of these numbers. So up to a factor $1+O(kn^{-1/10})$ the probability is $\frac kn$ times the principal cofactor of $I-\mathsf P$, where $\mathsf P$ is the transition matrix of the random walk which goes from a cell $(a,j)$ to a uniformly random cell $(\bary a,j')$, $j'\ne j$, and conversely. The matrix $\frac{\J-I}{k-1}$ of order $k$ has the eigenvalues $1$ and, $k-1$ times, $-\frac1{k-1}$. So $\mathsf P$ has the eigenvalues $\pm1$ and, $k-1$ times each, $\pm\frac1{k-1}$, and the cofactor is
\[
 \frac1{2k}\prod_{\lambda\ne1}(1-\lambda)=\frac1{2k}\cdot2\Bigl(1-\frac1{(k-1)^2}\Bigr)^{k-1}.\qedhere
\]
\end{proof}

Different pairs of rows use different cells. So $\PP(\mathcal E_{\rm row})$ and $\PP(\mathcal E_{\rm col})$ are products of $\frac k2$ probabilities of this kind.

\subsection{A relation between signs}

\begin{lemma}\label{lem:signrel}
Identify $V_1$ and $V_2$ with $\{1,\dots,n\}$. Then $\prod_i\sgn M_i\cdot\prod_j\sgn M'_j=\sg$ for all bijections $g_{ij}$.
\end{lemma}
\begin{proof}
Consider the permutations
\[
 \widehat M(u,i)=(M_i(u),i),\quad\widehat M'(u,j)=(M'_j(u),j),\quad\widehat\varphi(u,i)=(u,\varphi_u(i)),\quad\widehat\psi(v,i)=(v,\psi_v(i))
\]
of $\{1,\dots,n\}\times\{1,\dots,k\}$. We have $\widehat M'\widehat\varphi=\widehat\psi\widehat M$: if $uv$ is the edge of $M_i$ at $u$, and if it belongs to $M'_j$, then both sides send $(u,i)$ to $(v,j)$. Take the signs.
\end{proof}

If $\mathcal E$ occurs, then $\sgn M_{2i-1}\sgn M_{2i}=(-1)^{n-1}$ for every pair of rows, and the same is true for the $\frac k2$ pairs of columns. So the product of all signs is $1$. Hence $\PP(\mathcal E)=0$ if $\sg=-1$.

\subsection{Decoupling rows and columns}
For a cell $\beta=(a,d)$ let $\beta^\ast=(\bary a,\bary d)$. Let $\tau=(g_c)$ and $\tau'=(g'_c)$ be two independent copies of the random bijections. For a set $U$ of cells let $\mathcal Z_U$ be the event that all pairs of rows of $\tau$ are Hamiltonian, and all pairs of columns of $\tau_U$, where $\tau_U$ agrees with $\tau$ on $U$ and with $\tau'$ on the other cells. So $\PP(\mathcal Z_\varnothing)=\PP(\mathcal E_{\rm row})\PP(\mathcal E_{\rm col})$, and if $U$ contains all cells, $\PP(\mathcal Z_U)=\PP(\mathcal E)$. We add the cells one after the other.

Let $\beta=(a,d)\notin U$ and $\kappa=m_\beta$. Fix all bijections except those of $\beta$ in $\tau$ and in $\tau'$. Starting from a point $y\in T_\beta$ follow the edges of the rows $a,\bary a$ of $\tau$, beginning with $M_{\bary a}$, until a point of $S_\beta$ is reached. This defines a bijection $\rho_1\colon T_\beta\to S_\beta$. Define $\rho_2$ in the same way with the columns $d,\bary d$ of $\tau_U$, beginning with $M'_{\bary d}$. In $\mathcal Z_U$ the bijection of $\beta$ in $\tau$ has to close $\rho_1$, and the one in $\tau'$ has to close $\rho_2$; in $\mathcal Z_{U\cup\{\beta\}}$ the bijection of $\beta$ in $\tau$ has to close both. Let $\pi=\rho_2\rho_1^{-1}$. Given all the other bijections, the two events have the probabilities $\kappa^{-2}$ and $\kappa^{-2}\Rt_\kappa(\pi)$ if the other pairs of rows of $\tau$ and of columns of $\tau_U$ are Hamiltonian, and if there is no cycle in the rest of the rows $a,\bary a$ of $\tau$ and of the columns $d,\bary d$ of $\tau_U$; otherwise both events are impossible. Therefore
\begin{equation}\label{eq:step}
 \PP(\mathcal Z_{U\cup\{\beta\}}\cap\mathcal B)=\PP(\mathcal Z_U)\,\E\bigl[\Rt_\kappa(\pi)\,\ind_{\mathcal B}\bigm|\mathcal Z_U\bigr]
\end{equation}
for every event $\mathcal B$ which does not depend on the bijections of $\beta$ in $\tau$ and in $\tau'$. We use this mainly when $\mathcal B$ is the sure event.
Let $\theta_\beta=(k-1)^{-2}$ if $\beta^\ast\in U$, and $\theta_\beta=0$ otherwise. We shall prove that, for a typical profile and a suitable order of the cells,
\begin{equation}\label{eq:stepvalue}
 \E[\Rt_\kappa(\pi)|\mathcal Z_U]=\frac{1+\E[\sgn\pi|\mathcal Z_U]}{1-\theta_\beta}+O(kn^{-1/10}),
\end{equation}
\begin{equation}\label{eq:meansign}
 \E[\sgn\pi|\mathcal Z_U]=0\ \text{ for all cells but the last one, and }\ \sgn\pi=\sg\ \text{ on $\mathcal Z_U$ for the last one.}
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:E}]
The case $\sg=-1$ was treated above. Let $\sg=1$. Multiply \eqref{eq:step}, for the sure event $\mathcal B$, over the $k^2$ cells. For each of the $\frac{k^2}2$ sets $\{\beta,\beta^\ast\}$, the factor $(1-(k-1)^{-2})^{-1}$ occurs once, when the second one of the two cells is added. The errors add up to $O(k^3n^{-1/10})=O(n^{-1/20})$. So $\PP(\mathcal E)=(1+\sg)\PP(\mathcal E_{\rm row})\PP(\mathcal E_{\rm col})(1-(k-1)^{-2})^{-k^2/2}(1+O(n^{-1/20}))$. Insert Lemma~\ref{lem:best} for the $k$ pairs of rows and of columns.
\end{proof}

We note for later use that before the last step, by induction,
\begin{equation}\label{eq:lowerZ}
 \PP(\mathcal Z_U)\ge\tfrac12\PP(\mathcal Z_\varnothing)\ge n^{-2k}.
\end{equation}

\begin{proof}[Proof of \eqref{eq:meansign}]
Fix an identification of $S_\beta$ with $T_\beta$, and let $g$ and $g'$ be the bijections of the cell $\beta$ in $\tau$ and in $\tau'$. On $\mathcal Z_U$ we have $\sgn(\rho_1g)=(-1)^{\kappa-1}=\sgn(\rho_2g')$, and therefore $\sgn\pi=\sgn(g)\sgn(g')$.

\emph{Neighbours.} We call two cells \emph{neighbours} if they are $(a,d)$ and $(\bary a,d')$ with $d'\ne d$, or $(a,d)$ and $(a',\bary d)$ with $a'\ne a$. We claim that $\E[\sgn\pi|\mathcal Z_U]=0$ if $\beta$ has a neighbour $\gamma\notin U$. The cells $\beta$ and $\gamma$ are crossed. Since the profile is typical, there are two different points $y_1,y_2$ in $T_\beta\cap T_\gamma$, and two different points $x_1,x_2$ in $S_\beta\cap S_\gamma$. If $\gamma=(\bary a,d')$, exchange the values $y_1$ and $y_2$ in the bijection of $\beta$ and also in the one of $\gamma$, both in $\tau$. The rows $M_a$ and $M_{\bary a}$ of $\tau$ are then multiplied by the same transposition, so $M_a^{-1}M_{\bary a}$ does not change, and $\tau_U$ does not change either, as $\beta,\gamma\notin U$. If $\gamma=(a',\bary d)$, exchange in the same way the points $x_1$ and $x_2$ in the bijections of $\beta$ and of $\gamma$, both in $\tau'$. In the columns $M'_d$ and $M'_{\bary d}$ of $\tau_U$ these two points are then exchanged, so $M_d'^{-1}M'_{\bary d}$ is replaced by a conjugate permutation, and $\tau$ does not change. In both cases we have an involution which preserves the probability and the event $\mathcal Z_U$, and which changes the sign of exactly one of the bijections $g$ and $g'$. This proves the claim.

\emph{The order of the cells.} The graph on the $k^2$ cells defined by the neighbours is connected: neighbours of the first kind connect the $2k$ cells of a pair of rows, since $k\ge3$, and neighbours of the second kind connect different pairs of rows. Choose a cell $\beta_0$, and add the cells in the order of decreasing distance from $\beta_0$ in this graph. Then every cell $\beta\ne\beta_0$ has a neighbour which is nearer to $\beta_0$, and which is added later. So only the last cell $\beta_0$ remains.

\emph{The last cell.} Now $U$ contains all cells except $\beta$. On $\mathcal Z_U$, the product of the signs of the rows of $\tau$ and the product of the signs of the columns of $\tau_U$ are both equal to $(-1)^{(n-1)k/2}$. The columns of $\tau$ and of $\tau_U$ differ only in the cell $\beta$. So Lemma~\ref{lem:signrel} for $\tau$ gives $\sg=\sgn(g)\sgn(g')=\sgn\pi$.
\end{proof}

\subsection{Coincidences}\label{ss:coincidences}
To prove \eqref{eq:stepvalue} we have to estimate the number $\mathsf f$ of fixed points of $\pi$. They correspond to the points $y\in T_\beta$ with $\rho_1(y)=\rho_2(y)$, which we call coincidences. Let $\mathsf L(y)$ be the path from $y$ to $\rho_1(y)$ in the rows $a,\bary a$ of $\tau$, and let $\ell=\lfloor n^{1/10}\rfloor$.

(i) \emph{Direct coincidences.} If $\beta^\ast\in U$, let $\mathsf f_0$ be the number of points $y\in T_\beta\cap T_{\beta^\ast}$ which are images of points $u\in S_\beta\cap S_{\beta^\ast}$ under the bijection of $\beta^\ast$ in $\tau$. The edge $uy$ is in the row $\bary a$ of $\tau$ and in the column $\bary d$ of $\tau_U$, so $\rho_1(y)=\rho_2(y)=u$. We call these points direct coincidences. If $\beta^\ast\notin U$, let $\mathsf f_0=0$. In the first case, without conditioning, $\mathsf f_0$ is a hypergeometric variable with mean $\kappa(k-1)^{-2}(1+O(n^{-1/10}))$, and it differs from its mean by more than $n^{4/5}$ with probability at most $2\exp(-cn^{3/5})$. Let $\mathcal X$ be the event that $|\mathsf f_0-\theta_\beta\kappa|>C_1n^{9/10}$, where $C_1$ is a large constant. By \eqref{eq:lowerZ}, $\PP(\mathcal X|\mathcal Z_U)\le2n^{2k}\exp(-cn^{3/5})$, which is smaller than any power of $n$.

(ii) \emph{Long paths.} The paths $\mathsf L(y)$ are disjoint and have at most $2n$ edges together. So at most $\frac{2n}\ell$ of them have more than $\ell$ edges.

(iii) \emph{Other coincidences.} Let $\mathsf n$ be the number of coincidences which are not direct and for which $\mathsf L(y)$ has at most $\ell$ edges. We claim that
\begin{equation}\label{eq:nn}
 \E[\mathsf n|\mathcal Z]\le C\ell\qquad\text{if $\mathcal Z$ is one of the events $\mathcal Z_U$ and $\mathcal Z_{U\cup\{\beta\}}$, and $\PP(\mathcal Z)>0$.}
\end{equation}
We call a cell $\gamma\ne\beta$ of the rows $a,\bary a$ \emph{private} if $\gamma\notin U$ or if $\gamma$ is not in the columns $d,\bary d$. The bijection $\rho_2$ depends only on the columns $d,\bary d$ of $\tau_U$. So it does not depend on the bijections of the private cells in $\tau$.

Let $y$ be a coincidence, let $x=\rho_1(y)=\rho_2(y)$, and follow the path $\mathsf L(y)$ backwards from its end $x$. Its last edge is in the row $\bary a$, and it is not in the column $d$, because $x\in S_\beta$. So the cell of this edge is private, or it is $\beta^\ast$ and $\beta^\ast\in U$. In the second case the edge joins $x$ to a point $v$ which is determined by $x$ and by the bijection of $\beta^\ast$ in $\tau$. If this is the only edge of $\mathsf L(y)$, then $y=v$ is a direct coincidence. Otherwise the edge before it is the edge of the row $a$ at $v$. It is not in the column $d$, because the path does not use the cell $\beta$, nor in the column $\bary d$, which contains another edge at $v$. So its cell is private.

Hence, if $y$ is counted by $\mathsf n$, then one of the first $\ell$ edges of $\mathsf L(y)$, traversed from $y$, is in a private cell and leads to a point $t(y)$, which is $x$ or $v$ and is \emph{determined by the bijections of the cells which are not private in $\tau$, and by $\tau'$}. Fix these bijections, and reveal the edges of $\mathsf L(y)$ one after the other, starting from $y$. Suppose that the next edge is in a private cell $\gamma$. Condition on $\mathcal Z$, on the bijections of all other cells, and on the edges of $\gamma$ which are already known; there are at most $\ell$ of them. After contracting these edges, as in the proof of Lemma~\ref{lem:edge}, the bijection of $\gamma$ is uniform among the bijections which close one or two given bijections, between sets with at least $\frac n{2k}-\ell$ elements. By Lemma~\ref{lem:edge} the next edge leads to $t(y)$ with probability at most $\frac{Ck}n$. So $y$ is counted with probability at most $\frac{C\ell k}n$, given $\mathcal Z$. Sum over the $\kappa\le\frac{2n}k$ points $y$.

(iv) \emph{Conclusion.} By (i), (ii) and (iii), $\mathsf f_0\le\mathsf f\le\mathsf f_0+\mathsf n+\frac{2n}\ell$. Let $\mathcal B$ be the event that $\mathsf n>\frac\kappa8$, and let $r=\E[\Rt_\kappa(\pi)|\mathcal Z_U]$. Suppose first that neither $\mathcal B$ nor $\mathcal X$ occurs. Since $\theta_\beta\le\frac19$, we have $\mathsf f\le\frac\kappa2$, and Lemma~\ref{lem:R}(b,c) gives $\Rt_\kappa(\pi)=\frac{\kappa}{\kappa-\mathsf f}(1+\sgn\pi)(1+O(\frac1\kappa))$. Hence
\[
 \Bigl|\Rt_\kappa(\pi)-\frac{1+\sgn\pi}{1-\theta_\beta}\Bigr|\le C\Bigl(\Bigl|\frac{\mathsf f}\kappa-\theta_\beta\Bigr|+\frac1\kappa\Bigr)\le C\Bigl(kn^{-1/10}+\frac{k\,\mathsf n}n\Bigr),
\]
and by \eqref{eq:nn} the conditional expectation of the right side is $O(kn^{-1/10})$. On $\mathcal B$ the factor $\Rt_\kappa(\pi)$ can be as large as $\kappa$, but it is absorbed by the change from $\mathcal Z_U$ to $\mathcal Z_{U\cup\{\beta\}}$. The event $\mathcal B$ does not depend on the bijections of $\beta$. If $\PP(\mathcal Z_{U\cup\{\beta\}})=0$, then $\Rt_\kappa(\pi)=0$ on $\mathcal Z_U$, almost surely. Otherwise, by \eqref{eq:step}, Markov's inequality and \eqref{eq:nn}
\[
 \E\bigl[\Rt_\kappa(\pi)\,\ind_{\mathcal B}\bigm|\mathcal Z_U\bigr]=\frac{\PP(\mathcal Z_{U\cup\{\beta\}}\cap\mathcal B)}{\PP(\mathcal Z_U)}\le\frac8\kappa\,C\ell\;\frac{\PP(\mathcal Z_{U\cup\{\beta\}})}{\PP(\mathcal Z_U)}\le\frac{C\ell k}n\,r .
\]
On $\mathcal X$ we use $\Rt_\kappa(\pi)\le\kappa$. Finally $\frac{1+\sgn\pi}{1-\theta_\beta}\le\frac94$, and $\PP(\mathcal B\cup\mathcal X|\mathcal Z_U)\le\frac{C\ell k}n$, again by \eqref{eq:nn}. Altogether
\[
 \Bigl|r-\frac{1+\E[\sgn\pi|\mathcal Z_U]}{1-\theta_\beta}\Bigr|\le C\Bigl(kn^{-1/10}+\frac{\ell k}n\,(1+r)\Bigr).
\]
As $\frac{\ell k}n\to0$, $r$ is bounded, and \eqref{eq:stepvalue} follows. This completes the proof of Proposition~\ref{prop:E}.\qed

\section{The small block}\label{sec:block}

\begin{proposition}\label{prop:block}
Uniformly for even $k$, $4\le k\le2b$, $\ \E_k(f_k-1)^2\le\frac C{k^2}+Cn^{-1/20}$.
\end{proposition}

By Section~\ref{ss:cells}, $\sum_{G\in\regs_k}\Col(G)^2=\sum w\,\PP(\mathcal E\cap\mathcal S)$, where the sum is over all profiles and $\mathcal S$ is the event that no edge belongs to two cells.

\subsection{Well crossed cells}
Say that two cells $(i,j)$ and $(i',j')$ are \emph{well crossed} if $i'\notin\{i,\bary\imath\}$ and $j'\notin\{j,\bary\jmath\}$. There are
\[
 n_\times=\tfrac12k^2(k-2)^2
\]
unordered pairs of well crossed cells.

\begin{lemma}\label{lem:avoidset}
Let $S$, $T$, $\rho_1$, $\rho_2$ and $\kappa$ be as in Lemma~\ref{lem:edge}, and let $g$ be uniformly random among the bijections which close $\rho_1$ and $\rho_2$, which we suppose to exist. Let $\mathsf K\subset S\times T$ with $|\mathsf K|\le3\kappa$, let every point belong to at most $D$ elements of $\mathsf K$, and let $q$ be the number of $(x,y)\in\mathsf K$ with $x\in\{\rho_1(y),\rho_2(y)\}$. Let $h\ge1$ with $4h+8\le\kappa$ and $\eps=C_1(D(h+1)+q+h)/\kappa$, with a suitable constant $C_1$. If $\eps\le1$, then the probability that $g(x)\ne y$ for all $(x,y)\in\mathsf K$ is $\e^{-|\mathsf K|/\kappa}+O(\eps+\frac{4^h}{h!})$.
\end{lemma}
\begin{proof}
This is the analogue of \cite[Lemma~10.1]{HDc}. Let $\mathsf X$ be the number of $(x,y)\in\mathsf K$ with $g(x)=y$, and $\lambda=|\mathsf K|/\kappa\le3$. Let $s<h$ and condition on $g(x)=y$ for $s$ given elements of $\mathsf K$. Contract them as in the proof of Lemma~\ref{lem:edge}: the rest of $g$ is uniform among the bijections which close two bijections, between sets with $\kappa-s$ elements. The set $\mathsf K_s$ of the remaining possible elements of $\mathsf K$ has $|\mathsf K|-O(Ds)$ elements, and at most $q+2s$ of them are excluded because $x$ is an image of $y$, since a contraction changes each $\rho_i$ at one point. By Lemma~\ref{lem:edge} the sum of the conditional probabilities over $\mathsf K_s$ is $\frac1{\kappa-s-1}\sum(1+\delta_{xy})$. The elements which are not excluded and have $\delta_{xy}\ne0$ have $x$ among the non-fixed points of the current permutation. If there are $\kappa_s^\circ$ of these, there are at most $D\kappa_s^\circ$ such elements, and the sum of their $|\delta_{xy}|$ is $O(D)$, \emph{whatever the number of fixed points}. So the sum of the conditional probabilities is $\lambda+O(\eps)$, for every choice of the $s$ elements. By iteration $\E(\mathsf X)_i=(\lambda+O(\eps))^i$ for $i\le h$. Now $|\ind_{\{\mathsf X=0\}}-\sum_{i<h}(-1)^i(\mathsf X)_i/i!|\le(\mathsf X)_h/h!$, and $\lambda+O(\eps)\le4$ if $C_1$ is chosen suitably.
\end{proof}

\begin{lemma}\label{lem:Scross}
Uniformly for the typical profiles with $\sg=1$ and for even $k$, $4\le k\le2b$,
\[
 \PP(\mathcal E\cap\mathcal S)\le\exp\Bigl(-\frac{k^2(k-2)^2}{2(k-1)^2}\Bigr)\,\PP(\mathcal E)\,\bigl(1+O(n^{-1/20})\bigr).
\]
\end{lemma}
\begin{proof}
For a set $\mathcal T$ of cells let $\mathcal D_{\mathcal T}$ be the event that $\mathcal E$ occurs and that no two cells of $\mathcal T$ have a common edge. So $\mathcal D_\varnothing=\mathcal E$, and $\mathcal D_{\mathcal T}=\mathcal E\cap\mathcal S$ if $\mathcal T$ contains all cells. Let $\beta\notin\mathcal T$, and let $n_{\mathcal T}$ be the number of cells of $\mathcal T$ which are well crossed with $\beta$. We show that
\begin{equation}\label{eq:addcell}
 \PP(\mathcal D_{\mathcal T\cup\{\beta\}})\le\e^{-n_{\mathcal T}/(k-1)^2}\,\PP(\mathcal D_{\mathcal T})\bigl(1+O(n^{-1/11})\bigr)+O\bigl(\exp(-cn^{1/10})\bigr).
\end{equation}
Fix all bijections except $g_\beta$, let $\rho_1,\rho_2\colon T_\beta\to S_\beta$ be the bijections defined by the rest of the pair of rows and of the pair of columns of $\beta$, and suppose that there is no cycle in this rest and that the other pairs of rows and columns are Hamiltonian; otherwise $\mathcal E$ is impossible. Under these conditions $\mathcal E$ means that $g_\beta$ closes $\rho_1$ and $\rho_2$. Let $\mathsf K$ be the set of $(x,y)\in S_\beta\times T_\beta$ such that $xy$ is an edge of a cell of $\mathcal T$ which is well crossed with $\beta$. For $\mathcal D_{\mathcal T\cup\{\beta\}}$ the bijection $g_\beta$ must also avoid $\mathsf K$. Every point belongs to at most $k$ elements of $\mathsf K$.

Let $\gamma$ be a cell of $\mathcal T$ which is well crossed with $\beta$. It is neither in the pair of rows nor in the pair of columns of $\beta$, so that \emph{$\rho_1$ and $\rho_2$ do not depend on $g_\gamma$}. The number $Y_\gamma$ of edges of $g_\gamma$ between $S_\beta$ and $T_\beta$ is hypergeometric with mean $\frac{|S_\gamma\cap S_\beta||T_\gamma\cap T_\beta|}{m_\gamma}=\frac{m_\beta}{(k-1)^2}(1+O(n^{-1/10}))$, and it differs from its mean by more than $n^{4/5}$ with probability at most $2\exp(-cn^{3/5})$. Let $h=\lceil n^{1/10}\rceil$. The number of edges $xy$ of $g_\gamma$ with $x\in\{\rho_1(y),\rho_2(y)\}$, $y\in T_\beta$, is at least $2h$ with probability at most $(\frac6h)^h$, because its factorial moment of order $h$ is at most $\frac{(3m_\gamma)^h}{(m_\gamma)_h}\le6^h$. These events do not depend on $g_\beta$. Suppose that none of them occurs, and that $\mathcal D_{\mathcal T}$ is possible. Then no edge is in two cells of $\mathcal T$. So
\[
 |\mathsf K|=\sum_\gamma Y_\gamma=m_\beta\Bigl(\frac{n_{\mathcal T}}{(k-1)^2}+O(n^{-1/11})\Bigr),
\]
where $n_{\mathcal T}\le(k-2)^2$, and the number $q$ of Lemma~\ref{lem:avoidset} is at most $2hk^2$. Lemma~\ref{lem:avoidset} with $D=k$ and $\eps=O(k^3n^{-9/10})$ gives \eqref{eq:addcell}.

Add the $k^2$ cells one after the other, starting from $\mathcal D_\varnothing=\mathcal E$. The sum of the $n_{\mathcal T}$ is $n_\times$. The additive errors are negligible, because $\PP(\mathcal E)\ge n^{-2k}$ for $\sg=1$ by Proposition~\ref{prop:E}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:block}}
Let $\theta=(k-1)^{-2}$, so that $k(k-2)=\theta^{-1}-1$. Then
\[
 \frac{k^2(k-2)^2}{2(k-1)^2}=\frac\theta2\Bigl(\frac1\theta-1\Bigr)^2=\frac1{2\theta}-1+\frac\theta2=\frac{k^2}2-k-\frac12+\frac\theta2 ,
\]
and since $k(k-1)-\frac{k^2}2=\frac12(\theta^{-1}-1)$, the constant in Proposition~\ref{prop:E} is $(1-\theta)^{(\theta^{-1}-1)/2}=\e^{-1/2}(1+O(\theta))$. So by this proposition and Lemma~\ref{lem:Scross}, for a typical profile
\[
 \PP(\mathcal E\cap\mathcal S)\le(1+\sg)\,n^{-k}\,\e^{-\frac{k^2}2+k}\bigl(1+O(k^{-2})+O(n^{-1/20})\bigr).
\]
By Lemma~\ref{lem:Ik}(a) and Proposition~\ref{prop:balance}, the sum of $w(1+\sg)$ over the typical profiles is at most $(1+O(n^{-1/10}))\main_k$, and the other profiles contribute at most $\e^{-n^{1/10}}\main_k$ to $\sum w\,\PP(\mathcal E\cap\mathcal S)$, which is negligible compared with $n^{-k}\e^{-k^2}\main_k$. With Lemma~\ref{lem:Ik}(b)
\[
 \Nreg_k\sum_G\Col(G)^2\le\bigl(1+O(k^{-2})+O(n^{-1/20})\bigr)n^{-k}\,\e^{k}\,(n!)^{2k}\,\e^{-k(k-1)} .
\]
By Lemma~\ref{lem:counts}(c), $(\Nreg_k\Phat_k)^2=(n!)^{2k}n^{-k}\,\e^{-k^2+2k}(1+O(\frac{k^3}n))$. The two main terms are equal, and so
\[
 \E_kf_k^2=\frac{\Nreg_k\sum_G\Col(G)^2}{(\Nreg_k\Phat_k)^2}\le1+O(k^{-2})+O(n^{-1/20}).
\]
Since $\E_kf_k=\frac{C_k}{\Nreg_k\Phat_k}=1+O(\frac{k^3}n)$, the proposition follows.\qed

\section{A polynomial without zeros}\label{sec:polynomial}

This section is the analogue of \cite[Section~4]{HDc}, which goes back to \cite[Appendix~A]{Mira} and \cite[Section~3]{DW}. We give complete proofs, because the matrices are no longer symmetric and because a second Gamma variable is needed.

\subsection{Statement}
Let $G\in\regs_j$, $Y=Y_G$, $B=B_G$, and let $\mathcal C$ be a uniformly random Hamilton cycle of $K_{n,n}$. Put
\[
 W_G(t)=\E\prod_{e\in\mathcal C}(1+tY_e),\qquad\text{so that}\qquad W_G(0)=1,\quad W_G(1)=\frac{\HP(G)}{n!\,(n-1)!\,p^{2n}} .
\]
Let $\eta=10^{-5}$, and let $L_0$ be a fixed integer with $\eta(L_0+1)\ge1200$.

\begin{lemma}\label{lem:zero}
Let $n$ be large, $j\ge b$ and $\norm{B_G}\le2j^{-1/3}$. Then $W_G(t)\ne0$ for $|t|\le j^\eta$, and $\log W_G(t)=o(n)$ there, for the branch which vanishes at $0$. Consequently
\begin{equation}\label{eq:finite}
 \log W_G(1)=\Lambda_G+O(n^{-4}),\qquad\Lambda_G:=\sum_{i=1}^{L_0}[t^i]\log W_G .
\end{equation}
\end{lemma}
The second assertion follows from the first by Cauchy's estimate: $|[t^i]\log W_G|\le Cnj^{-\eta i}$, and these numbers add up to $O(nj^{-1200})=O(n^{-4})$ over $i>L_0$. We now prove the first one.

\subsection{Two colours}
For complex numbers $t_1,t_2$ let
\[
 L(t_1,t_2)=\sum_{(E_1,E_2)}\ \prod_{e\in E_1}t_1B_e\prod_{e\in E_2}t_2B_e ,
\]
where $E_1$ and $E_2$ run over the sets of disjoint edges of $K_{n,n}$ such that $E_1\cup E_2$ contains no cycle; an edge which is in both sets is regarded as a cycle. Then $E_1\cup E_2$ is a linear forest $S$ whose paths are coloured alternately. A path of length $2i$ has two colourings, with the total weight $2(t_1t_2)^i$, and a path of length $2i+1$ has two colourings with the total weight $(t_1t_2)^i(t_1+t_2)$. With $k$, $o$, $e$ as in Lemma~\ref{lem:forest},
\begin{equation}\label{eq:Lforest}
 L(t_1,t_2)=\sum_S2^e(t_1t_2)^{(k-o)/2}(t_1+t_2)^o\prod_{f\in S}B_f .
\end{equation}

\begin{lemma}\label{lem:cluster}
Under the hypotheses of Lemma~\ref{lem:zero}, let $r_j=j^{2\eta}$. For $|t_1|,|t_2|\le r_j$ we have $L(t_1,t_2)=\e^{\Phi(t_1,t_2)}$, where $\Phi$ is analytic, symmetric in $t_1,t_2$, vanishes at $0$, and $\Phi=o(n)$ uniformly.
\end{lemma}
\begin{proof}
\emph{Partial injections and determinants.} We call the elements of $V_1\sqcup V_2$ sites. Let
\[
 \Omega=\begin{pmatrix}0&t_1B\\t_2B^{\T}&0\end{pmatrix},
\]
a matrix indexed by the sites. Its rows and its columns sum to zero, the sums of the absolute values of their entries are at most $2r_j$, because $\sum_y|B_{xy}|\le2$, and $\norm\Omega\le r_j\norm B\le2j^{2\eta-1/3}$. A \emph{partial injection} of a set $T$ of sites is a set of arcs $x\to y$, $x\ne y$ in $T$, such that no site is the origin of two arcs or the end of two arcs. Let $\Pi(T)$ be the sum over the partial injections of $T$ of the products of the entries $\Omega_{xy}$ of their arcs. Only arcs between $V_1$ and $V_2$ contribute. An arc from $V_1$ to $V_2$ is an edge of colour $1$, and an arc from $V_2$ to $V_1$ is an edge of colour $2$; so partial injections correspond to pairs $(E_1,E_2)$ of sets of disjoint edges. We claim that
\begin{equation}\label{eq:PI}
 L(t_1,t_2)=\sum_{R}\det(-\Omega_R)\,\Pi(R^c),
\end{equation}
where $R$ runs over all sets of sites and $\Omega_R$ is the principal submatrix. Expand the determinant over the permutations $\sigma$ of $R$. The sign of $\sigma$ times $(-1)^{|R|}$ is $(-1)$ to the number of cycles of $\sigma$. So the right side is a sum over the partial injections of all sites and over the choices of some of their directed cycles, with a factor $-1$ for each chosen cycle. The sum over the choices is $0$ if there is a directed cycle, and $1$ otherwise.

\emph{A Gaussian representation.} Let $\alpha_x,\beta_x$ be variables attached to the sites, with the covariance matrix $\mathsf W=\begin{pmatrix}0&\Omega\\\Omega^{\T}&0\end{pmatrix}$, that is, $\E\alpha_x\beta_y=\Omega_{xy}$. By Wick's formula $\Pi(T)=\E_{\mathsf W}\prod_{x\in T}(1+\alpha_x)(1+\beta_x)$. Let
\[
 K=\Omega(I-\Omega)^{-1},\quad\Gamma=\mathsf W(I+\mathsf W)^{-1},\quad h(w)=\e^{-w+w^2/2},\quad u(w)=(1+w)h(w),
\]
\[
 u_x=u(\alpha_x)u(\beta_x),\qquad\gamma_x=u_x-h(\alpha_x)h(\beta_x) .
\]
We show that
\begin{equation}\label{eq:rep}
 L(t_1,t_2)=\det(I-\Omega)\,\det(I-\Omega\Omega^{\T})^{-1/2}\,X(V_1\sqcup V_2),\qquad X(S)=\sum_{Q\subset S}\det K_Q\;\E_\Gamma\Bigl[\prod_{x\in Q}\gamma_x\prod_{x\in S\setminus Q}u_x\Bigr].
\end{equation}
Since $I+K=(I-\Omega)^{-1}$, the determinant of $K+\operatorname{diag}(\ind_{R^c})=(I-\Omega)^{-1}\bigl(I-(I-\Omega)\operatorname{diag}(\ind_R)\bigr)$ is $\det\Omega_R/\det(I-\Omega)$. Expanding it along the diagonal entries we get $\det\Omega_R=\det(I-\Omega)\sum_{Q\supset R}\det K_Q$. Insert this in \eqref{eq:PI}, exchange the sums, and put $q_x=(1+\alpha_x)(1+\beta_x)$:
\[
 L=\det(I-\Omega)\sum_Q\det K_Q\,\E_{\mathsf W}\Bigl[\prod_{x\in Q}(q_x-1)\prod_{x\notin Q}q_x\Bigr].
\]
The rows and columns of $\Omega$ sum to zero, so $\sum_x(\alpha_x+\beta_x)$ has covariance zero with all variables, and we may insert the factor $\exp(-\sum_x(\alpha_x+\beta_x))$. Now $(q_x-1)\e^{-\alpha_x-\beta_x}=\gamma_x\e^{-(\alpha_x^2+\beta_x^2)/2}$ and $q_x\e^{-\alpha_x-\beta_x}=u_x\e^{-(\alpha_x^2+\beta_x^2)/2}$. Completing the square, which is an identity of \cite{DW} in this context, gives
\[
 \E_{\mathsf W}\Bigl[f\exp\Bigl(-\frac12\sum_x(\alpha_x^2+\beta_x^2)\Bigr)\Bigr]=\det(I+\mathsf W)^{-1/2}\,\E_\Gamma f
\]
for real positive definite covariances of small norm, and in general by analytic continuation. Finally $\det(I+\mathsf W)=\det(I-\Omega\Omega^{\T})$.

\emph{The size of $K$ and $\Gamma$.} Let $\delta=8j^{2\eta-1/3}$. Then $\norm K,\norm\Gamma\le\delta$. The sums of the absolute values of the entries of a row or of a column of $K$ or $\Gamma$ are at most $\Delta_j:=j^{1/20}$. Indeed, expand in powers of $\Omega$ and $\mathsf W$. For the first $1000$ powers the row sums and column sums are at most $(2r_j)^{1000}=O(j^{0.03})$ each. For the other powers such a sum is at most $\sqrt{4n}$ times the norm, and $\sqrt n\,\delta^{1000}\to0$ since $n\le(j+3)^{200}$.

\emph{Polymers.} We have $\det K_Q=\sum_\sigma\prod_c\kappa_c$, over the permutations $\sigma$ of $Q$ and their cycles $c=(a_1\dots a_\lambda)$, with $\kappa_c=(-1)^{\lambda-1}K_{a_1a_2}K_{a_2a_3}\cdots K_{a_\lambda a_1}$. So $X(S)$ is a sum over the families of disjoint cycles in $S$. For such a family we call \emph{units} its cycles and the single sites which are in none of them. The function of a cycle $c$ is $\prod_{x\in c}\gamma_x$, and the function of a single site $x$ is $u_x$. Expand the expectation into joint cumulants of the functions of the units, and collect the sites of the units of each cumulant. This gives
\[
 X(S)=\sum_{\{P_1,\dots,P_m\}}\ \prod_i\zeta(P_i),
\]
over the partitions of $S$, where $\zeta(P)$ is the sum, over the families of disjoint cycles in $P$, of $\prod_c\kappa_c$ times the joint cumulant of all units of $P$. Write $\zeta(P)=\ind_{\{|P|=1\}}+\omega(P)$.

\emph{Estimate of a cumulant.} Let $v=|P|\ge2$, and let $P$ be divided into $n_1$ single sites and $m$ cycles. We use \eqref{eq:trees}. The set $\vartheta$ has $n_1+m-1$ pairs. Let $d_x$ be the number of its pairs which contain $\alpha_x$ or $\beta_x$; so $\sum_xd_x=2(n_1+m-1)$. The functions $u$ and $h$ are entire of growth $\e^{C|w|^2}$. At the origin of $\mathbb C^2$, $u_x-1$ vanishes to the order three, since $\log(1+w)-w+\frac{w^2}2=O(w^3)$, and $\gamma_x$ to the order one. By Cauchy's estimate a derivative of total order $d$ of $\gamma_x$, or of $u_x$ if $d\ge1$, is at most
\[
 C^{d+1}\sqrt{d!}\;|w_x|^{\max(1-d,0)}\e^{C|w_x|^2},\qquad\text{respectively}\qquad C^{d+1}\sqrt{d!}\;|w_x|^{\max(3-d,0)}\e^{C|w_x|^2},
\]
where $w_x=(\alpha_x,\beta_x)$. By the bound for the density in Section~\ref{ss:trees}, the integral in \eqref{eq:trees} is at most $C^v\delta^{s/2}\prod_x\sqrt{d_x!}$, where $s$ is the sum of $\max(3-d_x,0)$ over the single sites and of $\max(1-d_x,0)$ over the sites of cycles. (A single site has $d_x\ge1$, because $\vartheta$ connects at least two units, or else $n_1=0$.) We have
\[
 s\ge3n_1+(v-n_1)-2(n_1+m-1)=v+2-2m .
\]
In each cycle bound one factor $|K_{a_\lambda a_1}|$ by $\delta$. As $s\ge0$ and $s\ge v+2-2m$, the total power of $\delta$ is at least $m+\frac s2\ge\frac v2+1$.

\emph{Summation.} The pairs of $\vartheta$, regarded as pairs of sites, and the pairs of consecutive sites of the cycles, except those which we have just bounded, form a tree $\tau$ on $P$. Fix a site $a$ and sum over the sets $P\ni a$ with $v$ elements: number the other sites, which gives a factor $\frac1{(v-1)!}$, drop the condition that the sites are distinct, and sum over the positions of the sites from the leaves of $\tau$ towards $a$. Each edge of $\tau$ costs at most $\Delta_j$; an edge of a cycle may be used in both directions, and here one needs the row sums \emph{and} the column sums of $K$. A labelled tree $\tau$ arises from at most $C^v$ choices of the edges which belong to cycles, of the directions and of the variables $\alpha$ or $\beta$, and $d_x\le\deg_\tau x$. By Cayley's formula there are $(v-2)!/\prod_i(d_i-1)!$ trees with the degrees $d_1,\dots,d_v$, so $\frac1{(v-1)!}\sum_\tau\prod_x\sqrt{(\deg_\tau x)!}\le(\sum_{d\ge1}\sqrt{d!}/(d-1)!)^v\le C^v$. Hence
\[
 \sum_{P\ni a,\,|P|=v}|\omega(P)|\le C^v\delta^{\frac v2+1}\Delta_j^{v-1}\le C^vj^{-v/10}\qquad(v\ge2),
\]
since $\delta^{1/2}\Delta_j\le3j^{\eta-1/6+1/20}$. For $v=1$, $\omega(\{a\})=\E_\Gamma u_a-1+K_{aa}\E_\Gamma\gamma_a=O(\delta^{3/2})$.

\emph{Conclusion.} For $a\in S$ we have $X(S)=X(S\setminus\{a\})+\sum_{a\in P\subset S}\omega(P)X(S\setminus P)$, and $\vartheta_0:=\max_a\sum_{P\ni a}2^{|P|}|\omega(P)|\to0$. By induction on $|S|$, $X(S)\ne0$ and $|X(S\setminus\{a\})/X(S)|\le2$: indeed $|X(S\setminus P)|\le2^{|P|-1}|X(S\setminus\{a\})|$, so the sum is at most $\vartheta_0|X(S\setminus\{a\})|$. Moreover $X(S)/X(S\setminus\{a\})=1+O(\vartheta_0)$. Multiplying $2n$ quotients we get $\log X(V_1\sqcup V_2)=o(n)$. The logarithms of the two determinants in \eqref{eq:rep} are $O(\delta n)$. So $L\ne0$, and $\Phi=\log L=o(n)$. Exchanging the colours shows that $L$ and $\Phi$ are symmetric.
\end{proof}

\subsection{Two Gamma variables}
For integers $a\ge1$ and $o\ge0$,
\begin{equation}\label{eq:beta}
 \frac{a!\,(a-1)!\,(2a+o-1)!}{(2a-1)!}=a\int_0^\infty\!\!\int_0^\infty(g_1g_2)^{a-1}(g_1+g_2)^o\,\e^{-g_1-g_2}\dif g_1\dif g_2 :
\end{equation}
put $g_1=gs$, $g_2=g(1-s)$; the integral is $\int_0^1(s(1-s))^{a-1}\dif s\int_0^\infty g^{2a+o-1}\e^{-g}\dif g$. Let $S$ be a linear forest with $a=n-\frac{k+o}2\ge1$. Since $2a+o=2n-k$, \eqref{eq:forest} and \eqref{eq:beta} give the contribution of $S$ to $W_G(t)$, which is $t^k\,\PP(S\subset\mathcal C)\prod_SY_f$. With $t_i=\frac{tn}{g_i}$ we have
\[
 2^e(g_1g_2)^{a-1}(g_1+g_2)^o(tn)^k=(g_1g_2)^{n-1}\cdot2^e(t_1t_2)^{(k-o)/2}(t_1+t_2)^o .
\]
So by \eqref{eq:Lforest} the forests with $a\ge1$ contribute
\begin{equation}\label{eq:Wmain}
 W^{\rm main}(t)=\frac1{n!\,(n-1)!}\int_0^\infty\!\!\int_0^\infty\e^{-g_1-g_2}(g_1g_2)^{n-1}\,(\mathsf AL)\Bigl(\frac{tn}{g_1},\frac{tn}{g_2}\Bigr)\dif g_1\dif g_2 ,
\end{equation}
where $\mathsf A$ multiplies the term of $S$ in \eqref{eq:Lforest} by $a=n-\frac{k+o}2$. (The empty forest has $a=n$.) The terms with $a=0$ disappear. The factor $a$ has no analogue in \cite{HDc}.

\begin{lemma}\label{lem:A}
For $|t_1|,|t_2|\le\frac12r_j$ we have $\mathsf AL=n\,\e^{\Phi}(1+o(1))$, uniformly. The polynomial $\mathsf AL$ has degree at most $n-1$ in each variable.
\end{lemma}
\begin{proof}
The term of $S$ is proportional to $P^{(k+o)/2}q^o$ with $P=t_1t_2$ and $q=\frac1{t_1}+\frac1{t_2}$. So $\mathsf A=n-\mathsf X$, where $\mathsf X=P\partial_P$ for fixed $q$. In the variables $t_1,t_2$ this is
\[
 \mathsf X=\frac{t_1^2\,\partial_1-t_2^2\,\partial_2}{t_1-t_2},
\]
because this operator maps $\log P$ to $1$ and $q$ to $0$. Hence $\mathsf AL=\e^\Phi(n-\mathsf X\Phi)$. As $\Phi$ is symmetric, $t_1^2\partial_1\Phi-t_2^2\partial_2\Phi$ vanishes for $t_1=t_2$, and $\mathsf X\Phi$ is analytic for $|t_1|,|t_2|<r_j$. For $|t_2|\le\frac12r_j$ apply the maximum principle in $t_1$ on the circle $|t_1|=\frac34r_j$, where $|t_1-t_2|\ge\frac14r_j$; by Cauchy's estimate the derivatives of $\Phi$ are $o(n)/r_j$ there, so $\mathsf X\Phi=o(n)$. In a term with $a\ge1$ the exponents of $t_1$ and $t_2$ are at most $\frac{k+o}2=n-a\le n-1$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:zero}}
Let $|t|\le j^\eta$. We may suppose that $j$ is so large that $4j^\eta\le\frac12r_j$.

\emph{The integral.} Put $g_i=nx_i$ in \eqref{eq:Wmain}. For $|x_i-1|\le\frac12$ the integrand is, up to the constant $n^{2n}$, equal to
\[
 n\,\frac{1+o(1)}{x_1x_2}\,\e^{n\Psi(x_1,x_2)},\qquad\Psi(x_1,x_2)=\sum_{i=1}^2(\log x_i-x_i)+\frac1n\Phi\Bigl(\frac t{x_1},\frac t{x_2}\Bigr),
\]
where the $1+o(1)$ is analytic. The last term of $\Psi$ is $o(1)$ for complex $x_i$ with $|x_i-1|\le\frac12$, and its derivatives are $o(1)$ for $|x_i-1|\le\frac13$. So $\Psi$ has a critical point $x^*=(x_1^*,x_2^*)=(1,1)+o(1)$, and its Hessian matrix there is $-I+o(1)$. Move the two segments $[\frac34,\frac54]$ to $x_i^*+[-\frac14,\frac14]$; on the connecting pieces, and on the parts of the original domain with $x_1,x_2\ge\frac14$ and $x_1$ or $x_2$ outside $[\frac34,\frac54]$, $\Re\Psi\le-2-0.02$, and the integral converges at infinity. On the new segments $\Re(\Psi(x)-\Psi(x^*))\le-\frac14|x-x^*|^2$. Laplace's method shows that this part of the integral is
\[
 (1+o(1))\,n^{2n}\cdot n\cdot\frac{2\pi}n\,\e^{n\Psi(x^*)},
\]
of modulus $n^{2n}\e^{-2n+o(n)}$. Suppose now that $x_1<\frac14$ or $x_2<\frac14$. By Lemma~\ref{lem:A} and the maximum principle, applied in each variable outside the disc of radius $4j^\eta$, $|\mathsf AL(\frac t{x_1},\frac t{x_2})|\le\e^{o(n)}\prod_{i:\,x_i<1/4}(4x_i)^{-(n-1)}$. So the factor $x_i^{n-1}$ is replaced by $4^{-(n-1)}$, and since $\log4>1$ this part is exponentially smaller than the main one.

\emph{The remainder.} It remains to consider the linear forests with $a=0$ and $S=\mathcal C$. A forest with $a=0$ consists of paths of odd length which cover all vertices. It is obtained from a Hamiltonian pair $(M,M')$ by removing a nonempty set of edges of one of the two matchings, and by Lemma~\ref{lem:forest}(a), $n!(n-1)!\,\PP(S\subset\mathcal C)$ is the number of Hamiltonian pairs $(M,M')$ from which it arises by removing edges of $M'$, plus the number of those from which it arises by removing edges of $M$. Hence $W_G=W^{\rm main}+W^{\rm rem}$ with
\[
 W^{\rm rem}(t)=\frac1{n!\,(n-1)!}\sum_{(M,M')}\Bigl\{\prod_{M}tY\prod_{M'}(1+tY)+\prod_{M'}tY\prod_{M}(1+tY)-\prod_{M}tY\prod_{M'}tY\Bigr\},
\]
over all Hamiltonian pairs; the last term corrects the fact that the first two contain $S=\mathcal C$ twice. Each of the three sums has the form
\[
 \sum_{(M,M')}\prod_{x\in V_1}\mathsf a_{x,M(x)}\,\mathsf b_{x,M'(x)}=\frac1n\sum_{U_1\subset V_1,\,U_2\subset V_2}(-1)^{2n-|U_1|-|U_2|}\tr\bigl((\mathsf a_{U}\mathsf b_{U}^{\T})^n\bigr),
\]
by inclusion and exclusion over the vertices which are visited by a closed walk of length $2n$; $\mathsf a_U$ is the submatrix with rows in $U_1$ and columns in $U_2$. Here, up to the order, $\mathsf a=tY$ and $\mathsf b\in\{\J+tY,tY\}$, with $\norm{\mathsf a}\le2|t|nj^{-1/3}$ and $\norm{\mathsf b}\le2n$. So the sum is at most $4^n(\norm{\mathsf a}\norm{\mathsf b})^n$, and since $n!(n-1)!\ge n^{2n}\e^{-2n-o(n)}$, $|W^{\rm rem}(t)|\le(C|t|j^{-1/3})^n\le\exp(-\frac n4\log j)$. (Estimating term by term would not be sufficient, since $|Y_e|$ can be as large as $\frac nj$.)

\emph{Conclusion.} As $n!\,(n-1)!=n^{2n}\e^{-2n+o(n)}$, the main part of $W_G(t)$ has modulus $\e^{o(n)}$, and the others are exponentially small. So $W_G(t)\ne0$, and $\log W_G(t)=o(n)$: compare with the value $1$ at $t=0$ and use that the main part is $\exp(n\Psi(x^*)+2n+o(n))$, where $\Psi(x^*)=-2+o(1)$ depends analytically on $t$.\qed

\section{Concentration of the number of Hamiltonian pairs}\label{sec:conc}

\subsection{The coefficients}

\begin{lemma}\label{lem:shape}
There are finitely many graphs $F_i$, $i\in\mathcal I$, which do not depend on $n$ or $j$, each with a cycle, such that for $1\le j\le n$ and every $G\in\regs_j$
\[
 \Lambda_G=c_0+\sum_{i\in\mathcal I}c_i\,\inj(F_i,G),
\]
where $c_0$ and the $c_i$ depend only on $n$ and $j$. If $F_i$ has $v$ vertices, $e$ edges and $\chi$ components, then $|c_i|\le Cn^{1-\chi}j^{-e}$ and $v+1\le e+\chi$. Moreover $|\Lambda_G|\le Cn$.
\end{lemma}
\begin{proof}
The structure of the proof is that of \cite[Lemma~15.5]{Int}; the difference is in the weights.

\emph{The weights.} Let $1\le i\le L_0$. Then $[t^i]W_G=\sum_S\PP(S\subset\mathcal C)\prod_SY_f$, over the linear forests $S$ with $i$ edges, and all of them have $a\ge1$. In this part of the proof $k=i$, $o$ and $e$ are the numbers of Lemma~\ref{lem:forest} for $S$. Let $h=\frac{k+o}2$, so that $a=n-h$ in \eqref{eq:forest}. The probability \eqref{eq:forest} is then $2^e$ times a function of $k$ and a function of $h$. More precisely
\begin{gather*}
 \frac{n^k\,(2n-k-1)!}{(2n-1)!}=2^{-k}\prod_{l=1}^k\Bigl(1-\frac l{2n}\Bigr)^{-1},\\
 \frac{(n-h)!\,(n-h-1)!\,(2n-1)!}{n!\,(n-1)!\,(2n-2h-1)!}=4^h\prod_{l=1}^h\Bigl(1-\frac1{2(n-l+1)}\Bigr).
\end{gather*}
As $2h-k=o$, we obtain
\[
 n^k\,\PP(S\subset\mathcal C)=2^{e+o}\,q(k,h),\qquad q(k,h)=\prod_{l=1}^k\Bigl(1-\frac l{2n}\Bigr)^{-1}\prod_{l=1}^h\Bigl(1-\frac1{2(n-l+1)}\Bigr).
\]
For bounded $k,h$ it follows that
\[
 \log q(k,h)=\sum_{\nu=1}^Nn^{-\nu}P_\nu(k,h)+O(n^{-N-1}),
\]
where $P_\nu$ is a polynomial of degree at most $\nu+1$ without constant term; it is the sum of a polynomial in $k$ and of a polynomial in $h$. The numbers $k$, $o$ and $h$ are additive over the paths of $S$.

\emph{Cumulants.} Let $(k_s,h_s)$, $1\le s\le\chi$, be bounded, and let $\mathsf q(U)=q(\sum_{s\in U}k_s,\sum_{s\in U}h_s)$ for $U\subset\{1,\dots,\chi\}$. We claim that the joint cumulant
\begin{equation}\label{eq:cumulant}
 \sum_{\varpi}(-1)^{|\varpi|-1}(|\varpi|-1)!\prod_{U\in\varpi}\mathsf q(U)=O(n^{1-\chi}),
\end{equation}
where $\varpi$ runs over the partitions of $\{1,\dots,\chi\}$. Let $\chi\ge2$. Group the monomials of $P_\nu(\sum_Uk_s,\sum_Uh_s)$ according to the set $U'$ of the indices $s$ which they involve. This gives $\log\mathsf q(U)=\sum_{\varnothing\ne U'\subset U}\psi(U')$ up to a negligible error, where $\psi(U')$ does not depend on $U$, and is $O(n^{-\max(1,|U'|-1)})$ because a monomial of $P_\nu$ involves at most $\nu+1$ indices. So $\mathsf q(U)=\prod_{U'\subset U}(1+\phi(U'))$ with $\phi=\e^\psi-1$ of the same order, and \eqref{eq:cumulant} is the sum of the products $\prod\phi(U')$ over the families of sets which form a connected hypergraph on $\{1,\dots,\chi\}$. In such a family $\sum(|U'|-1)\ge\chi-1$.

\emph{Homomorphisms.} The sum over the forests $S$ is a combination of sums over injective placements of disjoint unions of paths. Remove the condition of injectivity by M\"obius inversion over a pair of partitions, of the vertices on each side. We get the sums $\homm(F,B)=\sum_\varphi\prod_{uv\in F}B_{\varphi(u)\varphi(v)}$ over all maps which preserve the sides, for bipartite multigraphs $F$. A vertex of degree one gives zero, since the rows and columns of $B$ sum to zero. Apart from $q$, the weights factorise over the components of $F$, and $k$ and $h$ are additive over these components. (The same $F$ may come from a bounded number of families of paths, with different values of $h$.) Hence the logarithm of $W_G$ is, up to a given order, the sum in which $q$ is replaced by its joint cumulants over the components. By \eqref{eq:cumulant}, $[t^i]\log W_G$ is a fixed finite combination of numbers $\homm(F,B)$, where the components of $F$ have minimum degree at least two; the coefficients do not depend on $G$, and they are $O(n^{1-\chi_0})$ if $F$ has $\chi_0$ components.

\emph{Subgraph counts.} Write $B_{xy}=\frac1jA_{xy}-\frac1n$ in $\homm(F,B)$, expand, and split according to which vertices have equal images. We obtain numbers $\inj(F',G)$ for simple graphs $F'$. If $\mu$ edges received the constant and $m$ edges the matrix $A$, and if $F'$ has $\chi$ components and $e$ edges, then the coefficient is $O(n^{1-\chi_0-\mu}j^{-m})$, $\chi\le\chi_0+\mu$ and $e\le m$; so it is $O(n^{1-\chi}j^{-e})$. If $F'$ is a forest, $\inj(F',G)$ is the number $n^\chi j^e$ of all homomorphisms, minus the numbers $\inj$ of the proper quotients of $F'$, which have fewer vertices, no more components and no more edges. By induction we may assume that $F'$ has a cycle, and then $v+1\le e+\chi$; the constants are $O(n)$. Finally $|c_i|\inj(F_i,G)\le Cn^{1-\chi}j^{-e}\cdot n^\chi j^{v-\chi}\le Cn$.
\end{proof}

\subsection{The main estimate}

\begin{proposition}\label{prop:conc}
Uniformly for $b\le j\le n$ (even or odd),
\begin{equation}\label{eq:conc}
 \E_j\Bigl|\frac{\HP}{y_j}-1\Bigr|\le C(j^{-3/2}+n^{-2}).
\end{equation}
If $4j\ge n$, then $\E_j\bigl(\frac{\HP}{y_j}-1\bigr)^2\le Cn^{-3}$ and $\log y_j=\log\bigl(n!\,(n-1)!\,p^{2n}\bigr)+\E_j\Lambda_G+O(n^{-3})$.
\end{proposition}
\begin{proof}
This is the proof of \cite[Proposition~16.3]{Int}, with Hamiltonian pairs instead of perfect matchings. By Lemmas~\ref{lem:shape} and~\ref{lem:countvar}(a), $\Var_{\mu_j}\Lambda_G\le Cj^{-3}$ for $j<n$. Let $\Delta(G)=\Lambda_G-\E_j\Lambda$.

\emph{Dense degrees: $4j\ge n$.} For $j=n$ there is nothing to prove. By Lemma~\ref{lem:shape}, $|c_i|\inj(F_i,G)\le Cn^{1-\chi}j^{v-e}n^{\chi}j^{-\chi}\le C\frac nj$, so $\Delta$ is bounded on all of $\regs_j$. Let $\Upsilon=\HP/(n!(n-1)!p^{2n}\e^{\E_j\Lambda})$. If $\norm{B_G}\le2j^{-1/3}$ then $\Upsilon=\exp(\Delta+O(n^{-4}))$ by Lemma~\ref{lem:zero}, and $|\Upsilon-1-\Delta|\le C(\Delta^2+n^{-4})$. By Lemma~\ref{lem:norm}(a) the other graphs have probability at most $\exp(-cn^{4/3})$, whereas $\Upsilon\le\e^{Cn}$ always, because $\HP\le n!(n-1)!$. Hence $\E_j\Upsilon=1+O(n^{-3})$ and $\E_j(\Upsilon-1)^2=O(n^{-3})$, and $\HP/y_j=\Upsilon/\E_j\Upsilon$.

\emph{Sparse degrees: $b\le j$ and $4j<n$.} Let $\xi=\HP/y_j$ and $\alpha=y_j/(n!(n-1)!p^{2n}\e^{\E_j\Lambda})$. We have $\E_j|\xi-1|=2\E_j(1-\xi)^+$, and if $\norm{B_G}\le2j^{-1/3}$ then $\log\xi=\Delta-\log\alpha+O(n^{-4})$. So
\[
 \E_j|\xi-1|\le2\E_j|\Delta|+2(\log\alpha)^++O(n^{-4}),
\]
by Lemma~\ref{lem:norm}(b), and we have to bound $\log\alpha$ from above. Call $G$ \emph{exceptional} if $\norm{B_G}>2j^{-1/3}$ or $|\Delta(G)|>1$, and let $\nu=\E_j[\HP\,\ind_{\{G\text{ exceptional}\}}]/y_j$. For the other graphs $\HP\le n!(n-1)!p^{2n}\e^{\E_j\Lambda+O(n^{-4})}(1+\Delta+\Delta^2)$. The last factor is positive for all values of $\Delta$, so $(1-\nu)\alpha\le1+O(n^{-4})+Cj^{-3}$. It is therefore sufficient to show that $\nu\le C(j^{-3/2}+n^{-2})$.

By the bijection of Lemma~\ref{lem:counts}(b), and since $n-j+2\ge\frac{3n}4$, the dense case and the Cauchy--Schwarz inequality give
\[
 \nu=\frac{\E_{j-2}[\HP(G'^c)\,r(G')]}{\E_{j-2}\HP(G'^c)}\le\bigl(2\,\E_{j-2}r\bigr)^{1/2},
\]
where $r(G')$ is the proportion of the Hamiltonian pairs $(M,M')$ of $G'^c$ for which $G=G'\cup M\cup M'$ is exceptional, and $r(G')=0$ if there are none. We show that $\E_{j-2}r\le C(n^{-4}+j^{-3})$.

(i) \emph{Norm.} If $M$ and $M'$ also denote the permutation matrices, $Y_G=(1-\frac2j)Y_{G'}-\frac2j\J+\frac1p(M+M')$. So $\norm{B_G}\le(1-\frac2j)\norm{B_{G'}}+\frac4j\le2j^{-1/3}$ if $\norm{B_{G'}}\le(j-2)^{-1/3}$, which fails with probability $O(n^{-4})$ by Lemma~\ref{lem:norm}(b).

(ii) \emph{Counts.} We have $\inj(F_i,G)=\inj(F_i,G')+\mathrm{new}_i$, where $\mathrm{new}_i$ counts the embeddings of $F_i$ into $G$ which use an edge of $M\cup M'$. With the coefficients $c_i$ for the degree $j$, $\Delta(G)=\Delta'(G')+O(\frac1j)+\sum_ic_i\,\mathrm{new}_i$, where $\Delta'=\sum_ic_i(\inj(F_i,G')-\E_{j-2}\inj(F_i,\cdot))$, because the means for the degrees $j$ and $j-2$ differ by a relative error $O(\frac1j)$, by Lemma~\ref{lem:incl}. So
\[
 \E_{j-2}r\le O(n^{-4})+C\,\E_{j-2}\Delta'^2+C\sum_ic_i^4\,\E\,\mathrm{new}_i^4 ,
\]
and the second term is $O(j^{-3})$. For the last one expand $\mathrm{new}_i^4$ over four embeddings $\varphi_1,\dots,\varphi_4$ of $F=F_i$, and let $F^\cup$ be the union of the images. For a nonzero term $S=F^\cup\cap(M\cup M')$ meets every $\varphi_lF$, and $F^\cup\setminus S\subset G'$. By Lemma~\ref{lem:exchange}(a) for the graph $G'^c$, and since $\mu_{j-2}(F^\cup\setminus S\subset G')\le C(\frac jn)^{|F^\cup\setminus S|}$ by Lemma~\ref{lem:incl}, the probability of these inclusions is at most $Cj^{|F^\cup\setminus S|}n^{-|F^\cup|}\le Cj^{4(e-1)}n^{-|F^\cup|}$. By Lemma~\ref{lem:countvar}(b), applied to one embedding after the other, $\sum n^{-|F^\cup|}\le Cn^{4(\chi-1)}$. So $c_i^4\,\E\,\mathrm{new}_i^4\le Cj^{-4}$.
\end{proof}

\section{Comparison with the product of the means}\label{sec:entropy}

\subsection{The construction}
Let $\DD_n$ be the number of the lists
\[
 \bigl(M_0;(M_1,M_2),(M_3,M_4),\dots,(M_{n'-1},M_{n'})\bigr)
\]
of disjoint perfect matchings of $K_{n,n}$ whose pairs are all Hamiltonian; if $n$ is even, there is no $M_0$. For $n$ odd it is important to put the single matching at the beginning: then all the graphs which appear below have even degrees, and the last block consists of pairs only. The number of these lists does not depend on the position of the single matching, and
\begin{equation}\label{eq:Dn}
 \DD_n=\pro_n\,\Lat_n=2^{n'/2}\,\bigl(\tfrac{n'}2\bigr)!\;\HD_n ,
\end{equation}
as in \eqref{eq:HDp}. The aim of this section is the following statement.

\begin{proposition}\label{prop:product}
$\displaystyle\DD_n\sim P,\qquad P:=z_n^{\parity}\,\Phat_{n'}=z_n^{\parity}\prod_{\substack{2\le j\le n'\\j\text{ even}}}y_j .$
\end{proposition}

Let $\Qlaw$ be the law of the following construction: if $n$ is odd choose $M_0$ uniformly at random; then remove successively uniformly random Hamiltonian pairs from the graph which remains, as long as there are any. For even $j$ let $\Gamma_j\in\regs_j$ be the graph which remains when its degree is $j$. Let $\delta_j=\frac12\E_j|\HP/y_j-1|$. This is the total variation distance between $\mu_j$ and the law with density $\HP/y_j$ with respect to $\mu_j$. By Proposition~\ref{prop:conc}, $\sum_{j\ge b}\delta_j\le Cb^{-1/2}$.

\begin{lemma}\label{lem:typical}
Under $\Qlaw$, with probability $1-o(1)$ the construction reaches $\Gamma_b$, and in probability $\sum_j|\HP(\Gamma_j)/y_j-1|\to0$, where the sum is over the even $j$ with $b<j\le n'$, and $f_b(\Gamma_b)\to1$.
\end{lemma}
\begin{proof}
In the first $\frac b2$ steps all graphs satisfy Lemma~\ref{lem:counts}(a), so these steps are possible and contribute $O(\frac{b^3}n)$ to the sum. We show that the law of $\Gamma_{n'-b}$ is within $o(1)$ of $\mu_{n'-b}$, in total variation. Let $G^{(1)}$ be the union of the first $\frac b2$ pairs. By Lemma~\ref{lem:counts}(a) every possible value of the list $(M_0;(M_1,M_2),\dots,(M_{b-1},M_b))$ has the same probability up to a factor $1+O(\frac{b^3}n)$, so we may suppose that this list is uniformly distributed. If $n$ is even, $G^{(1)}=\Gamma_{n-b}^c$ has the density $f_b/\E_bf_b$ with respect to $\mu_b$, and the claim follows from Proposition~\ref{prop:block}. If $n$ is odd, $\Gamma_{n'-b}^c=M_0\cup G^{(1)}\in\regs_{b+1}$ has a density proportional to
\[
 f^+(G)=\frac1{z_{b+1}}\sum_{M\subset G}f_b(G\setminus M),
\]
the sum over the perfect matchings of $G$. By the bijection which gives Lemma~\ref{lem:near}(b),
\[
 \E_{b+1}|f^+-1|\le\E_{b+1}\Bigl|\frac{\PM}{z_{b+1}}-1\Bigr|+\E_b\Bigl[|f_b(G')-1|\,\frac{\PM(G'^c)}{z_{n-b}}\Bigr],
\]
which tends to zero by Lemma~\ref{lem:concZ}, Lemma~\ref{lem:near}(a) and Proposition~\ref{prop:block}.

Now we couple the graphs $\Gamma_j$ with graphs $H_j$ of law $\mu_j$, for even $j$ from $n'-b$ down to $b$; this is the thinning argument of \cite[Appendix~B]{Mira}. Start with an optimal coupling of $\Gamma_{n'-b}$ and $H_{n'-b}$. Given $H_{j+2}$, couple it optimally with a graph $H^*$ which has the density $\HP/y_{j+2}$ with respect to $\mu_{j+2}$; they differ with probability $\delta_{j+2}$. Remove from $H^*$ a uniformly random Hamiltonian pair. By the bijection of Lemma~\ref{lem:counts}(b) the law of the result is $\mu_j$ biased by $\HP$ of the complement, which has the degree $n-j$. Its distance from $\mu_j$ is $\delta_{n-j}$; couple it optimally with $H_j$. In the construction remove the same pair if $\Gamma_{j+2}=H^*$, and an independent one otherwise. All indices $j+2$ and $n-j$ are at least $b$. So with probability $1-o(1)$ we have $\Gamma_j=H_j$ for all $j$. Since $\E\sum_j|\HP(H_j)/y_j-1|=\sum_j2\delta_j=o(1)$, and by Proposition~\ref{prop:block} for $H_b$, the lemma follows.
\end{proof}

\subsection{Lower bound}
A list of pairs which leads to a graph $\Gamma_b$ has the probability $\PM(K_{n,n})^{-\parity}\prod_{j>b}\HP(\Gamma_j)^{-1}$ under $\Qlaw$, and it can be completed in $\Col(\Gamma_b)=\Phat_bf_b(\Gamma_b)$ ways. Therefore
\begin{equation}\label{eq:lower}
 \frac{\DD_n}P=\E_\Qlaw\Bigl[f_b(\Gamma_b)\prod_{\substack{b<j\le n'\\j\text{ even}}}\frac{\HP(\Gamma_j)}{y_j}\Bigr]\ge1-o(1),
\end{equation}
because the variable is nonnegative (it is $0$ if the construction does not reach $\Gamma_b$) and tends to $1$ in probability by Lemma~\ref{lem:typical}. In particular $\DD_n>0$.

\subsection{Two early blocks}
\begin{lemma}\label{lem:two}
Let $G^{(1)}$ and $G^{(2)}$ be the unions of the first $\frac b2$ pairs and of the next $\frac b2$ pairs. Then $\E_\Qlaw f_b(G^{(1)})f_b(G^{(2)})\le1+o(1)$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:counts} and~\ref{lem:near}(a), up to a factor $1+O(\frac{b^3}n)$ the two lists of $\frac b2$ pairs have the uniform law on the pairs of lists with disjoint unions; for $n$ odd, the number of possible $M_0$ is constant up to such a factor. There are $C_{2b}$ of these pairs of lists. We may relabel the vertices of the second list by independent uniform permutations of $V_1$ and $V_2$, since $f_b$ is invariant. By Lemma~\ref{lem:pack} the expectation is at most
\[
 \Bigl(1+O\Bigl(\frac{b^3}n\Bigr)\Bigr)\e^{-b^2+O(b^4/n)}\,\frac{C_b^2}{C_{2b}}\Bigl(\frac{\E_bf_b^2}{\E_bf_b}\Bigr)^2,
\]
because the union of a uniformly random list has the density $f_b/\E_bf_b$. By Lemma~\ref{lem:counts}(c), $C_b^2/C_{2b}=\exp(b^2+O(\frac{b^3}n))$, and the last factor is $1+o(1)$ by Proposition~\ref{prop:block}.
\end{proof}

\subsection{Comparison of logarithms}
We call the pairs of a list \emph{colours}, and we say that the edges of $M_{2i-1}\cup M_{2i}$ have the colour $i$; there are $\frac{n'}2$ colours, and each of them is a graph of degree two. Let $\Fac$ be one of the $\DD_n$ lists. For even $j$ let $\Fac_j\in\regs_j$ be the union of $\frac j2$ colours chosen uniformly at random; $M_0$ is never used. For a \emph{cyclic word} $w=w_1\cdots w_l$ of even length $l\ge4$, assign distinct colours to its distinct letters, and count the sequences of distinct vertices $v_1,\dots,v_l$, $v_1\in V_1$, such that $v_iv_{i+1}$ (indices modulo $l$) has the colour of $w_i$. Let $X_w(\Fac)$ be the mean of this number over all assignments. Consecutive letters may be equal here. If $w$ has only one letter then $X_w=0$ for $n>l$, because a Hamilton cycle contains no shorter cycle.

\begin{lemma}\label{lem:logs}
There are a finite set $\mathcal W$ of cyclic words in which every letter occurs at least twice, and a constant $C$, such that uniformly in $\Fac$
\[
 \sum_{\substack{b<j\le n'\\j\text{ even}}}\bigl(\E\log\HP(\Fac_j)-\log y_j\bigr)\le\frac Cb\Bigl(1+\sum_{w\in\mathcal W}X_w(\Fac)\Bigr).
\]
\end{lemma}
\begin{proof}
This corresponds to \cite[Proposition~18.1]{Int}, which transposes \cite[Section~2.2 and Lemma~2.1]{Mira}. Here the colours have degree two, and if $n$ is odd some edges have no colour, so the computation has to be done again.

\emph{The norm.} We need Lemma~\ref{lem:norm}(b) for $\Fac_j$ in place of $G$, uniformly in $\Fac$. Let $A_i=M_{2i-1}+M_{2i}$ and choose each colour independently with probability $p=\frac jn$, with indicators $\xi_i$. Then $\sum_i\xi_iA_i-p\J=\sum_i(\xi_i-p)A_i-pM_0$, and $\norm{pM_0}\le1$. In the expansion of $\E\tr\bigl((\sum_i(\xi_i-p)A_i)(\sum_i(\xi_i-p)A_i)^{\T}\bigr)^q$ only the words of $2q$ colours contribute in which every colour occurs at least twice. If $s\le q$ colours are distinct, there are at most $C_qn^s$ words, and each of them contributes at most $n4^qp^s$. So the expectation is at most $C_qnj^q$. The number of chosen colours is a binomial variable with the parameters $\frac{n'}2$ and $p$, and $\frac j2$ is its mode, since $(\frac{n'}2+1)p$ is $\frac j2+p$ or $\frac j2+\frac p2$. So conditioning on exactly $\frac j2$ colours costs a factor at most $n$. Markov's inequality with $q$ large gives the claim.

\emph{Passing to polynomials.} By Jensen's inequality, Lemmas~\ref{lem:zero}, \ref{lem:shape} and~\ref{lem:norm}(b), $\log y_j\ge\log(n!(n-1)!p^{2n})+\E_j\Lambda_G-O(n^{-4})$. We have $2\le\HP(\Fac_j)\le n!(n-1)!$, since $\Fac_j$ contains a Hamiltonian pair. So when the norm of $B_{\Fac_j}$ is larger than $j^{-1/3}$ the logarithms are $O(n\log n)$, and otherwise $\log\HP(\Fac_j)=\log(n!(n-1)!p^{2n})+\Lambda_{\Fac_j}+O(n^{-4})$. Hence
\[
 \E\log\HP(\Fac_j)-\log y_j\le\sum_{i\in\mathcal I}c_i\bigl(\E\inj(F_i,\Fac_j)-\E_j\inj(F_i,G)\bigr)+O(n^{-4}).
\]

\emph{Terms of the second order.} Let $F$ be one of the $F_i$, with $v$ vertices, $e$ edges, $\chi$ components and $\varkappa$ pairs of adjacent edges, and let $(n)_F$ be the number of its embeddings $\varphi$ into $K_{n,n}$. By Lemma~\ref{lem:shape}, $c_i(n)_Fp^e=O(1)$. Let $\theta_s=(\frac j2)_s/(\frac{n'}2)_s$. If the edges of $\varphi F$ have colours, and $s$ different ones, then $\varphi F\subset\Fac_j$ with probability $\theta_s$. Choose $\varphi$ uniformly at random; if $n$ is odd, count $M_0$ as one more colour here. The image of a pair of edges of $F$ is uniformly distributed among the pairs of the same type, adjacent or disjoint. So two adjacent edges have images of the same colour with probability $\frac1{n-1}$ if $n$ is even and $\frac1n$ if $n$ is odd, and two disjoint edges with probability $\frac{2n-3}{(n-1)^2}$ and $\frac2n$, respectively. Hence the expected number of pairs of edges with the same colour is $\frac1n(2\binom e2-\varkappa)+O(n^{-2})$.

Let $n$ be even. Then
\[
 \theta_s=p^s\Bigl\{1-2\tbinom s2\Bigl(\frac1j-\frac1n\Bigr)+O(j^{-2})\Bigr\},\qquad\theta_{e-1}-\theta_e=p^e\,n\Bigl(\frac1j-\frac1n\Bigr)\Bigl(1+O\Bigl(\frac1j\Bigr)\Bigr).
\]
Apart from the embeddings for which the number $s$ of colours is at most $e-2$, $\E\inj(F,\Fac_j)/((n)_Fp^e)$ is therefore
\[
 1-2\tbinom e2\Bigl(\frac1j-\frac1n\Bigr)+\Bigl(2\tbinom e2-\varkappa\Bigr)\Bigl(\frac1j-\frac1n\Bigr)+O(j^{-2})=1-\varkappa\Bigl(\frac1j-\frac1n\Bigr)+O(j^{-2}),
\]
which is the value for $\mu_j$ given by Lemma~\ref{lem:incl}, up to $O(j^{-2})$. If $n$ is odd, $\theta_1=\frac j{n-1}=p(1+\frac1{n-1})$, and $\theta_e$ has an additional factor $1+\frac en+O(n^{-2})$, whereas no edge of $\varphi F$ is in $M_0$ with probability $1-\frac en+O(n^{-2})$. The two effects cancel up to $O(j^{-2})$. Here we use that $\varphi F$ contains two edges of $M_0$, or an edge of $M_0$ and two other edges of the same colour, only with probability $O(n^{-2})$. For two edges of $M_0$ this is clear. In the second case let $f$, $f'$, $f''$ be the corresponding edges of $F$. There is a vertex $x$ which is an end of exactly one of the edges $f'$ and $f''$, and which is not an end of $f$. The image of one end of $f$ determines the image of the other one, and then the images of all other vertices leave at most two possibilities for the image of $x$. The sum of the errors $O(j^{-2})$ over $j>b$ is $O(\frac1b)$.

\emph{Repeated colours.} It remains to consider the embeddings whose edges have $s\le e-2$ colours, with a given partition of the edges of $F$ into colour classes. Choose a cycle of $F$, and let $w$ be the word of its colours. Given the colours, the image of one vertex determines the image of its component up to at most $2^e$ possibilities, since a colour has degree two. So the number of these embeddings is at most $C(\frac{n'}2)_s\,n^{\chi-1}X_w(\Fac)$. Multiplied by $c_i\theta_s$ this is at most $Cn^{1-\chi}j^{-e}(\frac j2)_sn^{\chi-1}X_w\le Cj^{-2}X_w(\Fac)$; the terms which were subtracted in the main part are smaller. The sum over $j>b$ is at most $\frac CbX_w(\Fac)$. If a letter occurs only once in $w$, then the first vertex and the other colours determine the ends of the edge with this letter up to $2^l$ possibilities, hence its colour, and $X_w(\Fac)\le\frac{2^ln}{n'/2-l}=O(1)$. The remaining words are those of $\mathcal W$.
\end{proof}

\subsection{Upper bound}
Let $\U$ be the uniform law on the $\DD_n$ lists, and let $\Ent$ be the relative entropy, with respect to $\Qlaw$, of the law under $\U$ of the part of the list which precedes $\Gamma_b$. Under $\U$ this part has the probability $\Col(\Gamma_b)/\DD_n$, so
\begin{equation}\label{eq:kl}
 \Ent+\log\frac{\DD_n}P=\E_\U\log f_b(\Gamma_b)+\sum_{\substack{b<j\le n'\\j\text{ even}}}\E_\U\log\frac{\HP(\Gamma_j)}{y_j}.
\end{equation}
For every function $g>0$ of this part of the list, $\E_\U\log g\le\Ent+\log\E_\Qlaw g$. (This is also true if $\Qlaw$ gives a positive probability to lists which cannot be continued.) Under $\U$ the pairs are exchangeable. We use this three times.

(1) $\Gamma_b$ has under $\U$ the law of $G^{(1)}$ and of $G^{(2)}$. So by Lemma~\ref{lem:two}
\[
 2\,\E_\U\log f_b(\Gamma_b)=\E_\U\log\bigl(f_b(G^{(1)})f_b(G^{(2)})\bigr)\le\Ent+o(1).
\]

(2) $\Gamma_j$ has under $\U$ the law of $\Fac_j$, where $\Fac$ is itself random with the law $\U$. So Lemma~\ref{lem:logs} bounds the sum in \eqref{eq:kl} by $\frac Cb(1+\sum_{w\in\mathcal W}\E_\U X_w)$.

(3) For $w\in\mathcal W$ we have $\E_\U X_w\le\Ent+C_w$. Indeed $\E_\U X_w=\E_\U\mathsf Y$, where $\mathsf Y$ is the number of cycles with the word $w$ when the letters are the first colours. By the variational inequality with $g=\e^{\mathsf Y}$ it suffices that $\E_\Qlaw\e^{\mathsf Y}=O(1)$. Under $\Qlaw$ the first colours have a bounded density with respect to independent, uniformly random Hamiltonian pairs, by Lemmas~\ref{lem:counts}(a) and~\ref{lem:near}(a), so we may suppose that they are independent. Each counted cycle meets at most $C$ counted cycles. So if $\mathsf Y\ge Cs$, there are $s$ counted cycles without common vertices. There are at most $\frac{n^{ls}}{s!}$ possible sets of $s$ disjoint cycles, and by Lemma~\ref{lem:forest}(b) each of them occurs with probability at most $(\frac Cn)^{ls}$. Hence $\PP(\mathsf Y\ge Cs)\le\frac{C^s}{s!}$, and $\E\e^{\mathsf Y}=O(1)$.

Altogether
\[
 \Ent+\log\frac{\DD_n}P\le\frac{\Ent}2+O\Bigl(\frac{\Ent+1}b\Bigr)+o(1).
\]
By \eqref{eq:lower} the logarithm is at least $-o(1)$. So $\Ent=o(1)$, and then $\log\frac{\DD_n}P\le o(1)$. This proves Proposition~\ref{prop:product}.\qed

\section{The constant}\label{sec:constant}

\subsection{A symmetry}
\begin{lemma}\label{lem:symmetry}
Let $\rat_j=\frac{y_j}{z_jz_{j-1}}$ for $2\le j\le n$. Then $\rat_j=\rat_{n+2-j}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:counts}(b), $\Nreg_jy_j=\Nreg_{j-2}y_{n+2-j}$. By Lemma~\ref{lem:near}(b), applied twice, $\Nreg_jz_jz_{j-1}=\Nreg_{j-1}z_{j-1}z_{n-j+1}=\Nreg_{j-2}z_{n-j+2}z_{n-j+1}$. Divide.
\end{proof}

In the product $P$ of Proposition~\ref{prop:product} the even degrees occur, and $\prod_{j=1}^nz_j=z_n^{\parity}\prod_{j\text{ even},\,j\le n'}z_jz_{j-1}$. Hence \emph{exactly}
\begin{equation}\label{eq:quotient}
 \frac P{\prod_{j=1}^nz_j}=\prod_{\substack{2\le j\le n'\\j\text{ even}}}\rat_j .
\end{equation}

\begin{lemma}\label{lem:rho}
Uniformly for $\frac n2\le j\le n$, $\ \rat_j=\frac{\e}n\bigl(1+O(n^{-2})\bigr)$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:HD}]
Every factor $\rat_j$ of \eqref{eq:quotient} with $j<\frac n2+1$ is equal to $\rat_{n+2-j}$, and $n+2-j>\frac n2+1$. If $n$ is odd, the index $n+2-j$ is odd, but Lemma~\ref{lem:rho} is valid for both parities. So each of the $\lfloor\frac n2\rfloor$ factors is $\frac{\e}n(1+O(n^{-2}))$. By Proposition~\ref{prop:product} and \eqref{eq:Lsim}, $\DD_n/\Lat_n\sim(\frac{\e}n)^{\lfloor n/2\rfloor}$. With \eqref{eq:Dn} this is the theorem and the corollary.
\end{proof}

\subsection{Dense graphs: proof of Lemma~\ref{lem:rho}}
We determine the form of $\log\rat_j$ as a function of $j$, up to $O(n^{-2})$, with unknown coefficients. The symmetry then gives the coefficients.

Let $4j\ge n$ and $\lambda=\frac{1-p}p=\frac nj-1$. For perfect matchings there is a statement analogous to the last one of Proposition~\ref{prop:conc}, proved in the same way \cite[proof of Proposition~16.3]{Int}:
\[
 \log z_j=\log(n!\,p^n)+\E_j\Lambda_G^{\PM}+O(n^{-3}),\qquad\Lambda^{\PM}_G=\sum_{i=1}^{L_0}[t^i]\log W^{\PM}_G(t),
\]
where $W_G^{\PM}(t)=\E\prod_{x\in V_1}(1+tY_{x\sigma(x)})$ for a uniformly random bijection $\sigma$.

\emph{The form of the two means.} We claim that uniformly for $4j\ge n$
\begin{equation}\label{eq:forms}
 \E_j\Lambda_G=\alpha_n\lambda+\beta_n\lambda^2+O(n^{-2}),\qquad\E_j\Lambda^{\PM}_G=\alpha_n'\lambda+\beta_n'\lambda^2+O(n^{-2}),
\end{equation}
where $\alpha_n,\alpha_n'=O(1)$ and $\beta_n,\beta_n'=O(\frac1n)$ depend only on $n$. The coefficients of the polynomials $W_G$ and $W_G^{\PM}$, as polynomials in $t$ and in the entries of $Y$, do not depend on $j$. So by the first three parts of the proof of Lemma~\ref{lem:shape}, up to the homomorphisms, and after splitting these according to the coincidences of the vertices, $\Lambda_G$ is a finite combination of numbers $n^{1-\chi-k}\,\mathsf I(Q)$, with bounded coefficients which depend only on $n$ and $Q$. The same is true for $\Lambda_G^{\PM}$, by \cite[Lemma~15.4 and proof of Lemma~15.5]{Int}; there the weight of a set of $i$ disjoint edges is $\frac1{(n)_i}$. Here $Q$ is a bipartite multigraph with $k$ edges, $v$ vertices and $\chi$ components, all of minimum degree at least two, and $\mathsf I(Q)$ is the sum of $\prod_{uv\in Q}Y_{\varphi(u)\varphi(v)}$ over the injective maps $\varphi$ which preserve the sides.

If $u$ edges of $Q$ have multiplicity one, then $\E_j\mathsf I(Q)=O(n^{v-\lceil u/2\rceil})$ by Lemma~\ref{lem:moments}. (For $j=n$ we have $Y=0$.) So the contribution of $Q$ is $O(n^x)$ with $x=(v-k)+1-\chi-\lceil\frac u2\rceil$. In every component the number of vertices is at most the number of edges, with equality for cycles only, where a double edge is a cycle of length two. If $\chi=1$ and $Q$ is a cycle of length at least four, then $u\ge4$ and $x\le-2$. If $\chi=1$ and $v\le k-1$, then $x\le-2$ if $u\ge1$ or $v\le k-2$; if $u=0$, there are at most $\frac k2$ distinct edges, so $v\le\frac k2+1$, and $v=k-1$ implies $k\le4$. If $\chi=2$, then $x\le-2$ unless both components are double edges, and $x\le-2$ if $\chi\ge3$. So up to $O(n^{-2})$ only the following graphs contribute: a double edge, with $x=0$; and a triple edge, two double edges with a common vertex, and two disjoint double edges, with $x=-1$.

The entries of $Y$ are $\lambda$ on the edges of $G$ and $-1$ elsewhere, and $p=\frac1{1+\lambda}$. So for \emph{every} $G\in\regs_j$ the numbers $\mathsf I(Q)$ of these graphs are
\begin{gather*}
 \sum Y_{xy}^2=n^2\lambda,\qquad\sum Y_{xy}^3=n^2\lambda(\lambda-1),\\
 \sum_x\sum_{y\ne y'}Y_{xy}^2Y_{xy'}^2=n^3\lambda^2+O(n^2),\qquad\sum_{x\ne x'}\sum_{y\ne y'}Y_{xy}^2Y_{x'y'}^2=n^4\lambda^2+O(n^3),
\end{gather*}
and the third sum has the same value if the sides are exchanged. This proves \eqref{eq:forms}.

\emph{The form of $\rat_j$.} Let $\frac{2n}5\le j\le n$ and $\ell_j=\log(n\rat_j)-1$. In $\log y_j-\log z_j-\log z_{j-1}$ the factorials give $-\log n$, and the powers of $p$ give $n\log\frac j{j-1}$. So
\[
 \ell_j=n\log\frac j{j-1}-1+\E_j\Lambda_G-\E_j\Lambda_G^{\PM}-\E_{j-1}\Lambda_G^{\PM}+O(n^{-3}).
\]
Since $\frac nj=1+\lambda$, we have $n\log\frac j{j-1}=(1+\lambda)+\frac{(1+\lambda)^2}{2n}+O(n^{-2})$, and the value of $\lambda$ for the degree $j-1$ is $\lambda+\frac{(1+\lambda)^2}n+O(n^{-2})$. With \eqref{eq:forms} we obtain, uniformly for $\frac{2n}5\le j\le n$,
\begin{equation}\label{eq:quadratic}
 \ell_j=a_n+b_n\lambda+c_n\lambda^2+O(n^{-2}),
\end{equation}
where $a_n,b_n,c_n$ are bounded and depend only on $n$.

\emph{The coefficients.} For $j=n$ we have $\lambda=0$ and $\rat_n=\frac{(n-1)!}{d_n}$, where $d_n$ is the number of permutations of $n$ objects without fixed points. As $d_n=\frac{n!}\e+O(1)$, $\ell_n=O(n^{-2})$, and so $a_n=O(n^{-2})$. Now let $\frac{2n}5\le j\le\frac{3n}5$ and $j'=n+2-j$. By Lemma~\ref{lem:symmetry}, $\ell_j=\ell_{j'}$. The value of $\lambda$ for the degree $j'$ is $\frac{j-2}{n+2-j}=\frac1\lambda+O(\frac1n)$. So by \eqref{eq:quadratic}
\[
 \Bigl(\lambda-\frac1\lambda\Bigr)\Bigl(b_n+c_n\Bigl(\lambda+\frac1\lambda\Bigr)\Bigr)=O\Bigl(\frac{|b_n|+|c_n|}n+n^{-2}\Bigr).
\]
Take two values of $j$ for which $\lambda=\frac32+O(\frac1n)$ and $\lambda=\frac54+O(\frac1n)$. Then $\lambda-\frac1\lambda$ is bounded from below, and the two values of $\lambda+\frac1\lambda$ are $\frac{13}6$ and $\frac{41}{20}$, up to $O(\frac1n)$. Solving for $b_n$ and $c_n$ we get $|b_n|+|c_n|\le C\bigl(\frac{|b_n|+|c_n|}n+n^{-2}\bigr)$, and therefore $b_n,c_n=O(n^{-2})$. By \eqref{eq:quadratic}, $\ell_j=O(n^{-2})$ uniformly for $\frac{2n}5\le j\le n$, which is the lemma.\qed

\section{Numerical data and remarks}\label{sec:remarks}

\subsection{How the table was computed}
For $4\le n\le8$ all Hamiltonian decompositions were enumerated by computer, cycle after cycle; the cycle which contains a given edge is chosen first. By symmetry one may fix the matching which is left over if $n$ is odd, and the first cycle if $n$ is even. The numbers were also recomputed with other programs, which are not included, by AI agents who reread the proof. The case $n=3$ is immediate. The numbers $\Lat_n$ are taken from \cite{OEIS}.

For $n=9,10,11$ we used the construction of Section~\ref{sec:entropy}, slightly modified. Choose a uniformly random perfect matching $M$ of the current graph $G$, and then $M'$ uniformly at random among the $h$ perfect matchings of $G\setminus M$ which form a Hamiltonian pair with $M$. The product of the numbers $\PM(G)\,h$ over all steps, which is $0$ if the construction stops too early, is an unbiased estimator of $\DD_n$. The numbers $\PM(G)$ and $h$ are computed exactly. The last three lines of Table~\ref{tab:values} are based on about $4.5\cdot10^6$, $1.25\cdot10^6$ and $5.5\cdot10^5$ samples. We have also estimated $\frac n\e\rat_j$ on random regular graphs, for $n=8$ with $j=4,5,6$ and for $n=11$ with $j=5,6,8$. The six values were between $0.9996$ and $1.0000$, with standard errors of at most $3\cdot10^{-4}$, in agreement with Lemma~\ref{lem:rho}. \programsplace

\subsection{Tests of the lemmas}
The programs also check, on small cases and without exception: the formula \eqref{eq:forest} for $n=4$, on random sets of edges; Lemma~\ref{lem:integral} for all cycle types with $\kappa\le7$; the relation of signs of Lemma~\ref{lem:signrel} on $600$ pairs of lists; for two neighbouring cells, the fact that the mean of the sign in \eqref{eq:meansign} is zero, for all possible forms of the rest of the two rows in five small cases, where it is also seen that two common points of the cells are necessary; and the exact values of $\rat_j$ for $n\le8$, for which the symmetry of Lemma~\ref{lem:symmetry} holds and $n^2(\frac n\e\rat_j-1)$ is smaller than $3$ in absolute value, and smaller than $0.03$ for $n=7$ and $8$. For $k=4$ and some random profiles with $n=16$ we have simulated the bijections. For four profiles with $\sg=-1$ the event $\mathcal E$ did not occur in $3.6\cdot10^8$ trials, in agreement with the exact statement in Proposition~\ref{prop:E}. For seven profiles with $\sg=1$ we have estimated the quotient $\PP(\mathcal E)\PP(\mathcal A)/(\PP(\mathcal E_{\rm row})\PP(\mathcal E_{\rm col}))$, where $\mathcal A$ is the event that no pair of rows has a cycle in common with a pair of columns. The estimates were between $1.9$ and $2.8$. One expects that the limit is $2$: heuristically, $\PP(\mathcal A)$ is close to $(1-(k-1)^{-2})^{k^2/2}$, and this is the factor which appears in the proof of Proposition~\ref{prop:E}. For these seven profiles the estimates of $\PP(\mathcal A)$ were between $0.24$ and $0.87$, whereas the last expression is $0.39$; so $n=16$ is too small for a test of this heuristic. These tests do not replace the proofs.

\subsection{What is not proved}
We have no rate of convergence in Theorem~\ref{thm:main}. With the quoted results our proof gives an error which is a small power of $n$ at best; the errors in Table~\ref{tab:values} seem to be much smaller. The method does not apply to the Latin squares in which more pairs of rows than a perfect matching of the set of rows are prescribed to be Hamiltonian; for instance, we do not know the asymptotic probability that the $n-1$ pairs of consecutive rows are all Hamiltonian. We have not considered decompositions of other regular bipartite graphs, for which the results on perfect matchings and on Hamilton cycles in dense graphs suggest similar formulas.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The question was suggested by a formula of Astra~6.3, in unpublished notes, for the number of Hamilton cycles of a dense regular bipartite graph; this formula is not used here. The theorem, its proof and the text are due to Claude Opus~5.6 (Anthropic), used through Claude Code, except for what is credited to others in Section~\ref{ss:credit} and in the text. In particular the proof adapts those of our preprints \cite{HDc} and \cite{Int}; the first written proof of \cite{HDc} was produced with Neon, and it was corrected and completed with Claude. Claude also wrote and ran the programs and prepared the bibliography. The formal proof in Lean was written by AI agents (Claude Opus~5.6 and Claude Sonnet~5.6) and audited by a separate one (Claude Opus~5.6), which had written no part of it; the audit compared the formal statement with the text of the results. Several proofs in Sections~\ref{sec:signs}, \ref{sec:block} and~\ref{sec:conc} to~\ref{sec:constant} have been shortened, partly by following the formal proof. The author directed the work. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper, the formal statement, or the preprints \cite{Int,HDc} from which it takes results.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}